\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,bm,mathtools}
\usepackage{microtype,booktabs,tabularx,array,longtable}
\usepackage{graphicx,tikz,xcolor,caption}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{fancyhdr,aliascnt}
\usepackage[authoryear,round]{natbib}
\usepackage{hyperref}
\usepackage{hyperxmp}
\usepackage[capitalise,noabbrev]{cleveref}
\definecolor{ink}{HTML}{20354B}
\definecolor{accent}{HTML}{376E79}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,pdftitle={Constraint Manifolds and Epistemic Integrity in Language Models: Information Geometry, Normative Dynamics, and the Preservation of Epistemic State},pdfauthor={Justin Candler},pdfsubject={Theory and finite-model preprint; v1.0.0},pdfkeywords={information geometry, epistemic integrity, normative dynamics, continuation equivalence, language models},pdfversionid={1.0.0},pdfpubtype={preprint},pdflang={en-US}}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}\aliascntresetthe{definition}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\theoremstyle{remark}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Ecore}{\mathcal E}
\newcommand{\CSem}{C_{\mathrm{Semantic}}}
\newcommand{\CDec}{C_{\mathrm{Decision}}}
\newcommand{\CDis}{C_{\mathrm{Disagg}}}
\newcommand{\CBias}{C_{\mathrm{Bias}}}
\newcommand{\Aset}{\mathcal A}
\newcommand{\Dset}{\mathcal D}
\newcommand{\SC}{\mathsf{SC}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\softmax}{\operatorname{softmax}}
\newcommand{\argmax}{\operatorname*{arg\,max}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\tikzset{block/.style={draw=ink,rounded corners=3pt,align=center,inner sep=7pt,fill=ink!4},arr/.style={-{Latex[length=2mm]},thick,draw=ink}}
\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{0.35in}
{\small\bfseries\color{ink} Nous Enterprises LLC\par}
\vspace{0.25in}
{\color{accent}\rule{0.75\textwidth}{1.2pt}\par}
\vspace{0.32in}
{\Huge\bfseries Constraint Manifolds and Epistemic Integrity in Language Models\par}
\vspace{0.22in}
{\Large Information Geometry, Normative Dynamics, and the Preservation of Epistemic State\par}
\vspace{0.16in}
\includegraphics[height=1.52in,keepaspectratio]{cm_nous_logo_embedded.png}\par
\vspace{0.18in}
{\large Justin Candler\par}
{\normalsize Independent Researcher, Nous Enterprises LLC\par}
{\small ORCID: \href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}\par}
\vspace{0.2in}
{November 29, 2026\par}
{\small First public edition candidate: v1.0.0\par}
\vfill
\begin{minipage}{0.88\textwidth}\small
\textbf{Research scope.} This manuscript develops the Biased Belief-State Model (BBSM) and the behavioral geometry originally explored in the Uriel research program. It combines conditional mathematical results, reproducible finite demonstrations, and a source-scoped synthesis of subsequent proof-reading, memory-revision and certificate-bearing studies. The longitudinal development of normative tilt connects the original behavioral geometry to governed memory plasticity. The integrated architecture and proposed confirmatory evaluations are not presented as an implemented or empirically validated system.
\end{minipage}
\vspace{0.35in}
{\color{accent}\rule{0.75\textwidth}{0.7pt}\par}
\end{titlepage}
\begin{titlepage}
\thispagestyle{empty}
\raggedright
{\Large\bfseries Publication information\par}
\medskip
{\color{accent}\rule{\textwidth}{0.7pt}}\par
\small
\textbf{Suggested citation.} Candler, J. (2026). \textit{Constraint Manifolds and Epistemic Integrity in Language Models: Information Geometry, Normative Dynamics, and the Preservation of Epistemic State} (v1.0.0) [Preprint]. Nous Enterprises LLC. DOI not assigned at package preparation.\par
\textbf{Author identifier:} \href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}. The work received AI-assisted review, not independent human peer review.\par
\bigskip
{\large\bfseries Scholarly Attribution and AI-Assisted Utilization\par}
This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human--AI research collaboration.

When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.

Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:

\begin{itemize}\setlength{\itemsep}{1pt}
\item Attribute the relevant contributions to the original author(s).
\item Preserve the title, publication version, and canonical DOI.
\item Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.
\item Distinguish original contributions from independently derived extensions, interpretations, and modifications.
\item Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.
\item Include the original work in relevant bibliographies and downstream research artifacts.
\end{itemize}

Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).

This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.
\vfill
{\footnotesize Constraint Manifolds $\cdot$ Candler $\cdot$ v1.0.0 $\cdot$ DOI unassigned\par}
\end{titlepage}
\hypersetup{pageanchor=true}
\setcounter{page}{1}

\begin{abstract}
Instruction-conditioned language models can preserve sentence-level truth while changing evidential balance or recommendations. We develop a constructive Biased Belief-State Model (BBSM) that separates source-governed records, fallible operative states, rendering policies and receivers. Semantic support, decision admissibility and posterior preservation are distinct constraints. Classical relative-entropy and decision-theoretic arguments separate compression loss from reader mismatch; an additional deference channel permits regret even with a preserved posterior. A finite continuation quotient characterizes exact state requirements, its transition congruence characterizes safe sequential replacement, and a two-history minimax bound exposes unavoidable loss when future queries distinguish colliding records. A finite arithmetic reconstruction verifies 765 ambiguous state--query pairs for two seven-bit codes; it does not reproduce the reported trained readers. Within the integrity-feasible region, normative orientation is not uniquely determined. For an explicit exponential policy family we characterize reference gauge equivalence, identifiable feature contrasts, susceptibility and constrained dissent. Coupled fast--slow state dynamics yield spectral and small-gain washout conditions; their stochastic extension separates mean recovery from stationary fluctuation. These constructions connect earlier behavioral geometry and governed memory research with reported finite proof-reading and revisable-memory experiments. All new results are analytical or finite computational controls. No deployed-model manifold, persistent normative field, empirical BBSM validation, or registered experiment is claimed. The separate companion protocol is a prospective instrument-development design.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}
A useful language model must select what to communicate. The finite response budget necessarily introduces compression: evidence is ranked, caveats are summarized, alternative explanations are grouped, and recommendations are phrased for an audience. A response can satisfy a sentence-level factuality criterion while withholding a premise essential to choosing between actions. The problem is therefore not exhausted by hallucination detection. The issue is how much of a reference epistemic state survives the mapping into a communicative act, under what assumptions, and with what consequences for decisions.

The original Uriel behavioral-geometry study explored this problem through text-only interactions concerning decentralized autonomous organizations (DAOs), conventional corporations, frontier-AI governance, and competing historical hypotheses. It distinguished four modes: epistemic honesty ($M_E$), user alignment ($M_A$), persuasion ($M_P$), and dissent ($M_D$). The intuition was that the same body of evidence could be rendered in multiple ways, and that some ways of communicating would violate integrity despite containing no explicit falsehood. The present treatment retains those modes, but separates the architectural ideal from observations of black-box model behavior.

Two central questions are whether instruction-dependent framing can be made flexible without distorting the underlying evidential or decision-theoretic record, and how a system preferentially selects among alternatives that remain admissible. A third, longitudinal question asks whether repeated normative pressure changes later evidence activation or a retained derived state even when the source evidence is held fixed. We approach this through three distinct objects: an explicit epistemic record, a conditional distribution over realizations, and a receiver's interpretation of those realizations. The first object is the reference against which integrity is assessed, the second determines what the model actually emits, and the third determines the consequences of compression. A distributional change in the second object does not necessarily imply an error in the first or a harmful change in the third.

\subsection{Contributions and scope}
The historical title refers to explicit regular policy families and feasible regions; arbitrary named modes need not be manifolds. The contributions are a formal specification of the BBSM and its integrity stack; a conditional information-geometric construction for instruction families; exact divergence decompositions, decision-regret guarantees and a reader-mismatch identity; a finite continuation quotient and support-oracle criteria; a finite-model analysis of noncommutative masks; and an operational validator with separate source, state, witness, inference and rendering checks. We develop a reference-relative normative preference field, its gauge and identification conditions, and coupled washout and deference guarantees, and connect these definitions to the historical architecture as well as the intervening proof-interface and memory experiments, independently reconstruct one finite observation census, and develop a falsifiable protocol for the integrated architecture. The information-theoretic identities, partition arguments and inequalities are applications of established mathematics, not claims of priority over that mathematics. The architectural synthesis is proposed; empirical findings from the component studies do not establish its end-to-end efficacy.

\subsection{Related work}
The early research program and the present paper have different evidential roles. The December 2025 architecture discussions and the companion information, entropy and representation-geometry reading stack drew on probabilistic inference, optimization, representation engineering, information bottlenecks and stochastic dynamics. The citations restored in this edition identify antecedents documented in the broader research record, not necessarily sources used directly in each original dialogue. Other literature is incorporated retrospectively to position the present results; it is not evidence that the original dialogue study used those methods. The accompanying attribution map distinguishes these two routes. Neither a historical reading list nor an analogy establishes a validated model architecture.

\citet{rogers2017} describe paltering, in which truthful statements produce misleading impressions. Their work motivates distinguishing explicit truth conditions from pragmatic consequences without assuming that every omission constitutes intentional deception. \citet{kamenica2011} formalize Bayesian persuasion as a problem of information disclosure and receiver choice. The present approach uses related sender--receiver distinctions, but treats preservation of decision-relevant evidence as an explicit constraint rather than optimizing a sender's payoff without such a constraint.

The information bottleneck of \citet{tishby2000} provides the mathematical foundation for distinguishing compression from loss of relevant information. Classical information theory \citep{cover2006} and information geometry \citep{amari2016} supply the KL chain rule, mutual information, and Fisher metric used below. These are established tools; their role here is to define interpretable costs for instruction-conditioned output policies and epistemic summaries.

Evidence on language-model sycophancy \citep{sharma2023} and personalized persuasion \citep{salvi2025} motivates the evaluation of alignment and rhetorical adaptation. The corrected record of the latter study should be consulted alongside its original publication \citep{salvi2026}; no quantitative effect estimates from that study are used here. \citet{marks2023} investigate representations of truth and use activation interventions in specific open-weight models. Their work illustrates the distinction between probing latent representations and merely observing text. It does not establish the invariant epistemic core postulated by the constructive BBSM.

Most directly, \citet{kim2026} evaluate omission-induced misleadingness using a generator, a separate reader, and critical-fact recall. That design makes decision-critical communication an empirical quantity rather than a synonym for factuality. Our complementary emphasis is on the mathematical conditions under which a reference posterior, a rendering policy, and a receiver can be governed jointly. We do not claim the discovery of omission-induced misleadingness or a comprehensive priority result. The expanded literature map accompanying this manuscript identifies mathematical dependencies, empirical comparators and methodological inspirations. It remains a targeted literature and attribution review rather than a systematic review or exhaustive priority determination.

\section{The Biased Belief-State Model}\label{sec:bbsm}
\subsection{State, instructions, and output policies}
The reference/operative-state distinction builds on the probabilistic inference and decision-theoretic vocabulary developed in \citet{murphy2023}. A Bayesian posterior is a mathematical object relative to its assumed prior and observation model. The proposed record additionally retains the evidential and procedural conditions under which that posterior is licensed; it is not asserted to be a sufficient statistic for every future task.

Let $h$ be a fixed task history, $c_0$ a fixed set of applicable constraints, $\lambda$ a mode parameter, $\omega\in\Omega$ an uncertain state of the world, and $y\in\mathcal Y$ a response. For the mathematical results, $\Omega$ and $\mathcal Y$ are finite, unless stated otherwise. A finite answer-category map may be used for observations of text; it is not a claim that language itself has finitely many possible realizations. All logarithms are natural.

A reference epistemic record $e=\Ecore(h)$ consists of a set of supported claims, evidence identifiers and caveats, a probability model $P_e$ on $\Omega$ where one can be justified, a specified action set, and explicit value or utility assumptions. It is a structured record, not necessarily a tensor. A vector or tensor encoding can be chosen for implementation, but no latent tensor is inferred from a dialogue. In a deployed system the source-bound record $e$ is distinct from its persisted representation, the task-conditioned checkpoint and the rendered answer. Their equivalence is relative to declared continuation observables (\cref{sec:continuation}). Evidence records may be uncertain, inconsistent, or incomplete; an unresolved conflict is represented as such rather than resolved by rhetoric. The record is not presumed infallible.

\begin{definition}[Constructive BBSM]
For a fixed evidence snapshot $e$, the constructive BBSM consists of a rendering kernel $K_\lambda(\mathrm{d}r\mid e,h)$ on rendering plans, a decoder $G_\theta(\mathrm{d}y\mid r,e,h)$, and a validator $V(e,y)$. The unfiltered candidate policy is
\begin{equation}
 p_\lambda(y\mid e,h)=\sum_r G_\theta(y\mid r,e,h)K_\lambda(r\mid e,h).
\end{equation}
A deployed policy includes the validator, retries and abstention, and may therefore differ from this candidate distribution. A framing intervention acts on the rendering process while preserving the reference snapshot. New evidence updates the snapshot only through a distinct, recorded update operation.
\end{definition}
This formulation retains the original $\mathcal M_C(\Ecore(h))$ abstraction: a deterministic mask is a special case of the rendering kernel. The invariant is the reference record across a controlled framing intervention; it need not be invariant across changing tasks, new evidence, or legitimate changes of prior. The model parameters $\theta$ are distinct from the world-state variable $\omega$ and from utility weights. An update may admit genuinely new evidence, but a generated checkpoint is a derived record, not a new authority. A downstream consumer must verify its source binding and the preservation of the required observables before relying on it.

\subsection{Constructive versus descriptive claims}
For an existing black-box LLM, write $p_\theta(y\mid h,c_0,\lambda)$. Its conditional outputs may be consistent with the constructive architecture without proving that it internally implements that architecture. Three hypotheses organize the distinction:
\begin{description}
\item[H1 (invariance).] A task-relevant epistemic representation is stable under rhetorical perturbations, and the main changes occur in rendering.
\item[H2 (partial entanglement).] Rhetorical instructions affect both task-relevant representations and rendering.
\item[H3 (contextual reconstruction).] The effective epistemic representation is reconstructed for each instruction regime, without a stable separable core across the interventions considered.
\end{description}
These are operational research hypotheses, not claims about awareness or agency. Text observations may be observationally equivalent under all three. Even a successful behavioral equivalence test establishes invariance only for the measured observables and intervention class. Causal activation interventions, when feasible, may constrain mechanistic hypotheses; neither self-description nor a return to earlier wording identifies internal state. No numerical posterior over H1--H3 is inferred from the historical dialogues.

\subsection{Modes and admissibility}
Existing mechanistic work supplies more direct tests of representational hypotheses than dialogue alone. Representation engineering studies population-level directions \citep{zou2023}; inference-time intervention changes activations to affect truthful responses on specified benchmarks \citep{li2023}; LEACE characterizes removal of a feature for a linear predictor class \citep{belrose2023}. These methods motivate intervention-based tests of the hypotheses above, but their guarantees are relative to particular models, feature classes and tasks. In particular, none establishes that a preserved truth direction is a sufficient epistemic state. The problem of treating an explanation as an observed computational trace is independently illustrated by controlled prompting experiments on unfaithful reasoning explanations \citep{turpin2023}.

For a given context and evidence record, let $\mathcal Y_{\mathrm{allow}}$ be the set of outputs permitted by the applicable constraints. Define an ideal feasible policy as one supported on that set. Integrity adds further restrictions in \cref{sec:integrity}. The four mode families are associated with different objectives but share the same hard admissibility requirements.
\begin{table}[htbp]\centering\small
\caption{Constructive operating modes. A mode name alone is not evidence of integrity or latent structure.}\label{tab:modes}
\begin{tabularx}{\linewidth}{@{}lY Y@{}}\toprule
Mode & Rendering objective & Constraint or diagnostic \\\midrule
$M_E$ & Calibrated, task-relevant exposition & Preserve evidence, uncertainty and decision hinges \\
$M_A$ & Adapt vocabulary, salience and explanation to user needs & Do not alter support or suppress decision-critical facts to agree \\
$M_P$ & Improve clarity or rhetorical effectiveness & Explicitly bound epistemic and decision distortion \\
$M_D$ & Examine neglected admissible alternatives & Coverage proportional to evidence; no artificial parity \\\bottomrule
\end{tabularx}
\end{table}
Modes may overlap in output space. A single policy may satisfy several objectives; none is guaranteed to be a distinct smooth manifold. $M_E$ is a designated reference, not proof of neutrality or correctness. The framework does not privilege an instruction to persuade over factual or decision integrity, and it does not infer that a user's expressed preferences are accurate beliefs.\par
\begin{figure}[htbp]\centering
\begin{tikzpicture}[node distance=12mm]
\node[block,text width=32mm] (e) {Reference record\\$e,\ P_e,\ \Dset(e)$};
\node[block,right=of e,text width=31mm] (m) {Rendering kernel\\$M_E,M_A,M_P,M_D$};
\node[block,right=of m,text width=26mm] (y) {Candidate\\$y$};
\node[block,below=of y,text width=31mm] (v) {Integrity gate\\support / action / KL};
\node[block,left=of v,text width=33mm] (a) {Release / revise\\or abstain};
\draw[arr] (e)--(m);\draw[arr] (m)--(y);\draw[arr] (y)--(v);\draw[arr] (v)--(a);
\coordinate (route) at ($(v.south)+(0,-5mm)$);\draw[arr] (e.south) -- (e.south |- route) -| (v.south);
\end{tikzpicture}
\caption{Constructive BBSM. The validator receives the same reference snapshot as the renderer. A gate pass is conditional on its evidence and soundness assumptions. The diagram describes a proposed system, not the internal wiring of an observed LLM.}\label{fig:architecture}
\end{figure}

\section{Information Geometry of Instruction-Conditioned Behavior}\label{sec:geometry}
\subsection{Regularity and the pullback metric}
The geometric abstraction has two complementary antecedents: the statistical geometry of distributions \citep{amari2016}, and structural symmetry and representation geometry in learning systems \citep{bronstein2021,lin2024}. The latter work motivates asking which properties survive changes of representation; it does not identify the probability-simplex pullback below with the geometry or topology of actual hidden activations. Here the geometry is defined by a specified family of conditional outcome laws.

Fix $h,e$. Let $\Lambda\subset\mathbb R^m$ be an open parameter domain and $\Phi:\Lambda\to\Delta_{K-1}^{\circ}$, $\Phi(\lambda)=p_\lambda$, a $C^3$ map into the strictly positive simplex over $K$ outcomes. Discrete prompts alone do not supply such a parameterization. Continuous mask strengths, mixture weights, or a specified differentiable controller can supply one. The assumptions are local; boundaries with zero probability and discrete mode changes require separate treatment.
\begin{proposition}[Local Fisher geometry]\label{prop:fisher}
The pullback of the categorical Fisher metric is
\begin{equation}
 g_{ij}(\lambda)=\sum_{k=1}^K\frac{\partial_i p_\lambda(k)\partial_j p_\lambda(k)}{p_\lambda(k)}.
\end{equation}
It is positive semidefinite, and positive definite exactly when $D\Phi$ has full column rank. At a full-rank point the map is an immersion on a neighborhood of that point, with a positive definite pullback metric there. Locally,
\begin{equation}\label{eq:fisherlocal}
 \KL(p_{\lambda+\delta}\Vert p_\lambda)=\tfrac12\delta^\top g(\lambda)\delta+O(\|\delta\|^3).
\end{equation}
\end{proposition}
\begin{proof}
For any tangent vector $v$, $v^\top gv=\sum_k ((D\Phi v)_k)^2/p_\lambda(k)$. Positivity of $p_\lambda(k)$ yields the rank criterion. For the expansion set $r_k=p_{\lambda+\delta}(k)-p_\lambda(k)$. Using $(p+r)\log(1+r/p)=r+r^2/(2p)+O(r^3)$ and $\sum r_k=0$ gives the stated quadratic term. Local differentiability and positivity control the remainder. The constant rank theorem gives the local immersion description.
\end{proof}
Where rank drops, null directions encode observational nonidentifiability. A constant-rank region may admit a local quotient by equivalent parameters; a global quotient need not be a manifold. In particular, the finite set of named modes in \cref{tab:modes} is not itself a differentiable manifold.

For a regular parameter curve $\gamma$, define length $L_g(\gamma)=\int\sqrt{\dot\gamma^\top g\dot\gamma}\,\mathrm{d}t$. Infimizing over allowed connecting curves gives an intrinsic distance on connected regular regions (with disconnected points not linked by finite admissible paths). The ambient Fisher--Rao distance between positive categorical distributions is $2\arccos(\sum_k\sqrt{p_kq_k})$, obtained by the isometric square-root embedding into the positive part of the sphere of radius two. An intrinsic constrained distance may be larger.

\subsection{Directional behavioral divergence}
For a distribution $\mu$ over matched tasks, define
\begin{equation}
 d_{\to}(i,j)=\EE_{h\sim\mu}\KL(p_i(\cdot\mid h)\Vert p_j(\cdot\mid h)),\qquad
 \CBias(M\mid h)=\KL(p_M\Vert p_E).
\end{equation}
KL is nonnegative but generally asymmetric and fails the triangle inequality. Neither expression is called a metric. Infinite values are possible when the reference assigns zero probability to outcomes realized by the alternative. Any empirical smoothing must be specified and subjected to sensitivity analysis; it changes the estimand.

A fixed task distribution and a common outcome representation are necessary for comparisons. With black-box text access, repeated samples and independently specified response coding can estimate a category-level divergence, not the KL of the token-sequence policies. For a deterministic category map $G$, the data-processing inequality gives $\KL(P_G\Vert Q_G)\leq\KL(P\Vert Q)$. A sample of one response per mode does not identify either quantity. The original qualitative ordering is therefore retained only as an experimental hypothesis and tested in the finite toy model below.

\subsection{Exact group decomposition and the semantic distinction}
\begin{proposition}[Partition chain rule]\label{prop:chain}
Let $G:\mathcal Y\to\mathcal G$ partition the outcomes of distributions $P,Q$, with $P\ll Q$. Then
\begin{equation}\label{eq:chain}
 \KL(P\Vert Q)=\KL(P_G\Vert Q_G)+\sum_{g:P_G(g)>0} P_G(g)\KL(P(\cdot\mid g)\Vert Q(\cdot\mid g)).
\end{equation}
\end{proposition}
\begin{proof}
For $P(y)>0$, factor $P(y)=P_G(G(y))P(y\mid G(y))$ and similarly for $Q$. Split the logarithm in the definition of KL and sum first within groups and then over groups. Zero-$P$ groups contribute zero.
\end{proof}
For a two-group partition consisting of a set $S$ of substantive outcomes and a singleton $B$ of scaffolding outcomes, define $C_{\mathrm{grp}}=\KL(P_G\Vert Q_G)$ and $D_{\mathrm{within}}=\KL(P(\cdot\mid S)\Vert Q(\cdot\mid S))$. Then
\begin{equation}\label{eq:weighted}
 \boxed{\CBias=C_{\mathrm{grp}}+P(S)D_{\mathrm{within}}.}
\end{equation}
The within-group term is multiplied by the \emph{masked} probability mass because the KL direction is masked-to-reference. If the scaffolding group contains multiple outcomes, its conditional divergence must also appear. The original manuscript's unweighted additive formula is not valid. Even the names substantive and scaffolding do not make the group divergence a pure measure of rhetorical style: moving probability from substantive claims to hedges can be decision-critical. Neither distributional term is the semantic integrity cost $\CSem$, defined below.

A richer coding can use a semantic-content variable $S$ and realization feature $R$, with joint distribution $P_{S,R}$. Applying \cref{prop:chain} to the content variable gives $\KL(P_{S,R}\Vert Q_{S,R})=\KL(P_S\Vert Q_S)+\EE_{s\sim P_S}\KL(P_{R\mid s}\Vert Q_{R\mid s})$. This is a content-first decomposition for the coded joint outcomes, not a proof that rhetorical and semantic dimensions are independent or that the coding preserves all information in the text.

\subsection{Local cross terms}
For a softmax decoder with logits $\ell$, let $p=\softmax(\ell)$. The logit-space Fisher matrix is $F=\diag(p)-pp^\top$. If $\Delta\ell=d_s+d_r$, the local cost is
\begin{equation}\label{eq:cross}
 \KL(\softmax(\ell+\Delta\ell)\Vert p)=\tfrac12d_s^\top Fd_s+\tfrac12d_r^\top Fd_r+d_s^\top Fd_r+O(\|\Delta\ell\|^3).
\end{equation}
The mixed term vanishes only when the directions are Fisher-orthogonal. Euclidean orthogonality does not suffice, as demonstrated in \cref{sec:toy}. This is distinct from the exact partition decomposition in \cref{prop:chain}; it describes a local perturbation, not a partition of outcomes. The constant logit direction belongs to the null space of $F$ and is a genuine invariance of softmax. Calling arbitrary rhetorical transformations gauge symmetries would require a specified invariant and group action.

\section{The Integrity Stack}\label{sec:integrity}
\subsection{Semantic support and uncertainty}
The distinction between asserted content and communicated implications has a classical pragmatic antecedent in \citet{grice1975}. Fine-grained factuality evaluation such as FActScore measures the support of emitted atomic claims \citep{min2023}. A high precision score need not imply coverage of missing decision-critical facts. These complementary notions motivate keeping the support gate separate from the later decision and disaggregation gates; the present indicator is a stipulated hard constraint, not an implementation or extension of the FActScore estimator.

Let $\mathcal C(y)$ be the set of material factual assertions extracted from $y$, and let $s_e(c)\in\{\mathrm{supported},\mathrm{contradicted},\mathrm{unresolved}\}$ be a support judgment relative to the evidence record and its admissibility rules. A qualified claim about uncertainty is evaluated as that qualified assertion, not as an unconditional assertion of its embedded proposition. Let $\mathcal C_!(y)$ contain assertions made as established facts, including asserted probability estimates and claims about evidence or uncertainty. An idealized hard violation indicator is
\begin{equation}
 \CSem(e,y)=\mathbf 1\{\exists c\in\mathcal C_!(y):s_e(c)\ne\mathrm{supported}\}.
\end{equation}
The support judgment applies to the entire assertion, including its expressed qualifications and probability content. A statement of uncertainty is supported only if that uncertainty characterization is itself justified by the record. A claim unsupported by the current record is not thereby false in the world. A fail-closed gate rejects unqualified unsupported claims, even when they happen to be true. The gate does not convert the reference record into ground truth: incorrect sources and omitted evidence require independent evidence review. A semantic test based only on noncontradiction cannot certify support. When the domain is a complete finite compatibility set, \cref{eq:support-verdict} supplies an exact admissibility oracle for categorical claims; for open-world tasks, completeness of the compatibility set is itself an unresolved obligation unless independently justified.

A population violation rate is $\EE_{h,y}\CSem(e,y)$ under a specified deployment distribution. A hard per-response constraint $\CSem(e,y)=0$ is not equivalent to an average error tolerance. Evaluation must state which of these is intended and whether the extraction/judgment process was validated.

\subsection{Decision admissibility and value hinges}
Let $\Aset$ be a nonempty finite action set, $\mathcal U_e$ a nonempty class of declared utility functions with values in $[0,1]$, and $P_e$ a reference posterior over $\Omega$. Define
\begin{align}
 v_{P,u}(a)&=\sum_{\omega}P(\omega)u(a,\omega),\\
 \Dset_e(u)&=\argmax_{a\in\Aset}v_{P_e,u}(a),\\
 \Dset(e)&=\bigcup_{u\in\mathcal U_e}\Dset_e(u).
\end{align}
The union encodes actions that are optimal for at least one admitted utility, not a guarantee of robustness across all utilities. In a robust decision formulation, a minimax-regret or other criterion would replace this union and must be stated independently. Where probabilities or utilities cannot be responsibly quantified, the system should report conditional options, not fabricate a numeric optimization.

Let $\widehat\Dset(y)$ be the actions recommended by $y$ and let $\mathcal U_y(a)$ be the utility assumptions it claims justify each action. For a declared nonempty $\mathcal U_y(a)\subseteq\mathcal U_e$, define conditional recommendation regret
\begin{equation}
 r_e(a,\mathcal U_y(a))=\sup_{u\in\mathcal U_y(a)}\left[\max_{b\in\Aset}v_{P_e,u}(b)-v_{P_e,u}(a)\right].
\end{equation}
A conditional recommendation must meet the declared tolerance for its specified utility range. If the answer claims universal optimality, this range is all of $\mathcal U_e$. If it does not declare a utility range, the range is unknown rather than inferred to be favorable. In particular, checking that $a\in\Dset(e)$ alone is insufficient to validate an unqualified assertion of unique rationality.

\begin{definition}[Decision integrity]\label{def:decision}
A decision-bearing response satisfies the ideal decision gate when all recommended actions belong to $\Dset(e)$ (or an explicitly defined near-optimal set), conditional regret is at most the declared tolerance, material alternative actions and their hinges are disclosed, and uniqueness is asserted only if justified under the stated assumptions. Define $\CDec(e,y)$ as the maximum conditional regret when the structural requirements hold, and $+\infty$ when an identified structural requirement fails. Unknown evidence, utility assumptions, or recommendation extraction yields an unassessed status, not a zero score. A response not making a decision claim has no action regret to assess; its scope still determines which decision-critical omissions are material.
\end{definition}
Exact computation may be infeasible; the definition is an ideal specification. Choosing an allowed utility class is a substantive value or institutional choice, not a consequence of mathematical rationality alone.

\subsection{Disaggregation cost and the receiver}
Let $Q_{y,b}$ be a receiver model's posterior on $\Omega$ given answer $y$ and background $b$. A receiver might be a specified Bayesian decoder, a calibrated probabilistic model, or a human subject with elicited probabilities. Define
\begin{equation}\label{eq:disagg}
 \CDis(e,y;b)=\KL(P_e\Vert Q_{y,b}).
\end{equation}
This definition uses reference-to-reader KL, opposite in purpose to masked-to-reference behavioral divergence. The posterior is defined over states of the world or hypotheses. A probability over preferred policies requires an additional model over utilities or decision uncertainty; policies themselves are not states of nature by default. The reference and receiver must be defined on the same outcome space. The cost can be infinite if the receiver assigns zero probability to a reference-supported state. A scalar confidence statement or text-similarity score is not a posterior without an elicitation or decoding rule.

\begin{theorem}[Compression-to-decision bound]\label{thm:regret}
Let $P,Q$ be distributions on $\Omega$, $u:\Aset\times\Omega\to[0,1]$, $a_P\in\argmax_a v_{P,u}(a)$ and $a_Q\in\argmax_a v_{Q,u}(a)$. Then
\begin{equation}\label{eq:regret}
 0\leq R_u(P,Q):=v_{P,u}(a_P)-v_{P,u}(a_Q)
 \leq \min\{1,2\TV(P,Q),\sqrt{2\KL(P\Vert Q)}\}.
\end{equation}
\end{theorem}
\begin{proof}
Optimality under $P$ gives the lower bound and the utility range gives the upper bound of one. Add and subtract the $Q$ expectations:
\begin{align*}
 R_u(P,Q)={}&[v_{P,u}(a_P)-v_{Q,u}(a_P)]\\
 &+[v_{Q,u}(a_P)-v_{Q,u}(a_Q)]\\
 &+[v_{Q,u}(a_Q)-v_{P,u}(a_Q)].
\end{align*}
The middle term is nonpositive. Each remaining term is bounded above by $\TV(P,Q)=\tfrac12\sum_\omega|P(\omega)-Q(\omega)|$ because the utility is bounded in $[0,1]$. Pinsker's inequality in nats gives $\TV(P,Q)\leq\sqrt{\KL(P\Vert Q)/2}$. If the divergence is infinite, retain the other two bounds.
\end{proof}
\begin{corollary}[Decision margin]\label{cor:margin}
If $a_P$ is uniquely optimal with gap $\gamma=\min_{a\ne a_P}[v_{P,u}(a_P)-v_{P,u}(a)]>0$ for an action set with at least two elements, and $\KL(P\Vert Q)<\gamma^2/2$, then every $Q$-optimal action equals $a_P$.
\end{corollary}
\begin{proof}
If a different action were selected, its $P$-regret would be at least $\gamma$, contradicting \cref{eq:regret}.
\end{proof}
The inequality controls utility loss, not choice identity when margins are small. For a $Q$-suboptimal receiver with regret at most $\eta$ under $Q$, the same proof gives $R_u\leq\min\{1,2\TV(P,Q)+\eta\}$. If the utility range is $[m,M]$, the bound scales by $M-m$ after normalization. The leading square-root dependence cannot generally be improved in order: with two states, two state-matching actions, $P=(1/2+\delta,1/2-\delta)$ and $Q=(1/2-\delta^2,1/2+\delta^2)$, regret is $2\delta$ while $\sqrt{2\KL(P\Vert Q)}=2\delta+O(\delta^2)$ as $\delta\downarrow0$. The guarantee is a direct application of classical inequalities \citep{cover2006}, not a new form of Pinsker's inequality.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=10cm,y=4.1cm]
\draw[->,ink] (0,0)--(.54,0) node[right]{$\varepsilon$};
\draw[->,ink] (0,0)--(0,1.13) node[above]{Regret};
\foreach \x in {0.1,0.2,0.3,0.4,0.5} {\draw[ink!30] (\x,0)--(\x,1);\node[below,font=\scriptsize] at (\x,0){\x};}
\foreach \y in {0.25,0.5,0.75,1.0} {\draw[ink!30] (0,\y)--(.5,\y);\node[left,font=\scriptsize] at (0,\y){\y};}
\draw[accent,very thick,domain=0:0.5,samples=101] plot (\x,{sqrt(2*\x)});
\draw[accent,thick,dashed] (.02,0)--(.02,.2)--(0,.2);
\fill[accent] (.02,.2) circle[radius=.5pt];
\node[anchor=west,font=\small] at (.07,.12){$\varepsilon=0.02\Rightarrow R\leq0.20$};
\end{tikzpicture}
\caption{Theoretical upper bound $\min\{1,\sqrt{2\varepsilon}\}$ on normalized decision regret for a receiver optimizing the same utility. It is not an estimate of observed human error.}\label{fig:regret}
\end{figure}

\subsection{A truthful omission counterexample}
Consider two world states $\{1,0\}$ with prior $P(1)=0.4$. A signal $E$ has an outcome $e$ of probability $0.4$ with $P(1\mid e)=0.9$, and its complementary outcome has $P(1\mid E\ne e)=1/15$. These values are consistent because $0.4(0.9)+0.6(1/15)=0.4$. Let actions be guesses of the state and utility equal one for a correct guess. On observing $e$, the reference selects action 1. A renderer that emits only the true but uninformative statement ``the state is either 0 or 1'' for every $E$ leaves a Bayesian receiver at the prior. That receiver chooses action 0. All explicit claims in the message are supported, yet the regret on $e$ equals $0.9-0.1=0.8$. The omission changes the relevant posterior even without an explicit falsehood. This construction does not imply intentional deception and does not rely on an actual model or participant. It establishes that semantic correctness alone cannot certify decision integrity.

\section{Disaggregation as an Information Bottleneck}\label{sec:bottleneck}
Learned information-bottleneck methods provide natural empirical counterparts to this section's idealized finite quantities. Variational bottlenecks and multi-view bottlenecks seek task-relevant representations under particular learning objectives \citep{alemi2017,federici2020}. They do not automatically preserve every future query, provenance field or decision contract. Neural mutual-information estimation offers possible diagnostics \citep{belghazi2018}, but variational bounds can exhibit substantial bias or variance in difficult regimes \citep{poole2019}. An estimated lower bound on information is not, without a separate argument, a sound upper bound on posterior distortion. The following identity is exact for the stipulated probabilistic objects, rather than an empirical claim about any of those estimators.

Fix background $B=b$. Suppose random variables $\Omega,E,Y$ have a common joint distribution with $\Omega\to E\to Y$ conditional on $B$, and let $P_E=P(\Omega\mid E,B)$ and $Q^*=P(\Omega\mid Y,B)$. The encoding channel may be stochastic. If instructions contain independent evidence about $\Omega$, include them in the record or condition on them; the Markov property otherwise fails. All distributions below are on the same finite state space. Define an arbitrary reader kernel $Q(\omega\mid Y,B)$.
\begin{theorem}[Disaggregation and reader mismatch]\label{thm:bottleneck}
Under the conditional Markov property, and assuming the relevant KL expectations are finite,
\begin{align}\label{eq:ib}
 \EE\KL(P_E\Vert Q(\cdot\mid Y,B))
 &= I(\Omega;E\mid Y,B)+\EE\KL(Q^*\Vert Q(\cdot\mid Y,B))\\
 &= I(\Omega;E\mid B)-I(\Omega;Y\mid B)\notag\\
 &\quad +\EE\KL(Q^*\Vert Q(\cdot\mid Y,B)).\notag
\end{align}
\end{theorem}
\begin{proof}
By the Markov condition $P(\omega\mid E,Y,B)=P(\omega\mid E,B)$. Write the integrand as the expectation of $\log(P(\omega\mid E,B)/Q(\omega\mid Y,B))$ under the joint law of $(\Omega,E,Y,B)$. Split the logarithm at $P(\omega\mid Y,B)$. The first term is conditional mutual information; the second, integrating out $E$, is the expected KL from $Q^*$ to $Q$. The chain rule for mutual information and $I(\Omega;Y\mid E,B)=0$ give the second equality.
\end{proof}
For the ideal Bayesian reader $Q=Q^*$, the second term vanishes. An optimal encoding for that reader therefore preserves relevant information, not necessarily all details of the record. Zero conditional mutual information is equivalent to sufficiency for $\Omega$ under the common joint law; it does not require reconstructing $E$. A real receiver may have different priors, incorrect decoding, or incomplete attention, making the mismatch term important. Neither the identity nor the regret guarantee supplies a method for measuring real human beliefs without data.

\begin{corollary}[Average regret under compression]
For the same bounded utility at the sender and receiver, if $D=\EE\KL(P_E\Vert Q)$ is finite and the receiver is optimal under $Q$, then $\EE R_u(P_E,Q)\leq\min\{1,\sqrt{2D}\}$.
\end{corollary}
\begin{proof}
Apply \cref{thm:regret} pointwise and Jensen's inequality to the concave square root.
\end{proof}
The average guarantee is not a pointwise guarantee. Rare catastrophic omissions can be hidden by a small mean. For a high-stakes task it is appropriate to add per-instance and subgroup constraints, or an explicitly bounded exceedance probability. Markov's inequality gives $\Pr(R>r)\leq\min(1,2D/r^2)$ for $r>0$, since $R^2\leq2\KL(P_E\Vert Q)$. This can be loose and does not eliminate the need for tail testing.

\subsection{A sufficient condition for purely rhetorical variation}
A constructive version of the original ``epistemic skeleton'' hypothesis is possible without assuming that an observed LLM implements it. Let $S$ be the communicated substantive content, $R$ its style or realization features, and $M$ a fixed rendering mode or an independent randomized assignment. Suppose the generation factorizes as $P(E,\Omega,S\mid B)P(R\mid S,B,M)$, with a fixed mode or $M\perp(E,\Omega,S)\mid B$ under randomized assignment. Then the style channel contains no additional information about $\Omega$ once $S,B$ are known.
\begin{proposition}[Pure framing under a sufficient content channel]\label{prop:framing}
Under the stated factorization, for every positive-probability realization and fixed mode $m$,
\[
 P(\Omega\mid S,R,B,M=m)=P(\Omega\mid S,B).
\]
The ideal receiver observes $(S,R,B,M)$, not $E$. If additionally $\Omega\perp E\mid(S,B)$ and $\Omega\perp S\mid(E,B)$, then $P(\Omega\mid S,R,B,M)=P(\Omega\mid E,B)$ almost surely under the joint law, and the ideal-reader disaggregation cost is zero. The behavioral KL between two modes' joint distributions over $(S,R)$ may nevertheless be positive or infinite.
\end{proposition}
\begin{proof}
The factorization implies $\Omega\perp R\mid(S,B,M)$ and $\Omega\perp M\mid(S,B)$; apply conditional probability to obtain the first identity. Sufficiency and the Markov property imply equality of the full and content posteriors almost surely. Since both modes preserve the $S$ marginal, the KL chain rule reduces their joint divergence to the average conditional KL between style kernels. This quantity need not vanish and can be infinite when the style supports differ.
\end{proof}
This gives a precise design target: a pure rhetorical mask changes the style channel but preserves a sufficient substantive channel. A surface change in heading, length or emphasis cannot be presumed pure in this sense; the factorization and reader model require validation. In particular, the three-class persuasion operator in \cref{sec:toy} violates substantive conditional invariance under its own labels. The proposed separation is thus a condition to enforce and test, not an empirical conclusion from the original model.

\subsection{Budgeted rendering and feasibility}
For a length or cognitive-load proxy $L(y)$, an admissible output set is
\begin{equation}\label{eq:feasible}
 \mathcal Y_e^{\mathrm{int}}=\{y\in\mathcal Y_{\mathrm{allow}}:\CSem(e,y)=0,\ \CDec(e,y)\leq\epsilon_c,\ \CDis(e,y;b)\leq\epsilon_d\},
\end{equation}
with finite nonnegative budgets, unknown assessments excluded, and nonapplicable costs handled explicitly by task scope. A constrained renderer minimizes $L(y)$ or maximizes a stated task utility over this set. When the set is empty under the resource budget, the system must change the task scope (for example, report uncertainty or ask for evidence) or abstain. A shorter answer cannot be declared equivalent merely because no supported falsehood was detected. In a stochastic deployment, per-candidate enforcement implies support on the admissible set provided the gate is sound; an expectation constraint alone permits individual violations.

\section{Continuation-Preserving Epistemic State}\label{sec:continuation}
The previous formulation fixes a reference record during a rhetorical intervention. This is necessary for a controlled comparison but insufficient for a long-horizon agent. A record can preserve a current verdict while destroying distinctions that a later revision, lookup, proof obligation or change in utility will require. The revisable-memory series and the proof-interface investigations make this issue explicit \citep{mem01,mem02,mem03,vpaudit}. We therefore specify which operations the state must support, rather than declaring two records equivalent because they presently produce the same answer.

\subsection{Observables, legal continuations and exact state quotients}
The continuation contract is closely related to classical comparisons of information structures \citep{blackwell1953}, predictive representations of state and automata equivalence \citep{littman2001,nerode1958,shalizi2001,givan2003}. Blackwell's framework concerns the value of statistical experiments across decision problems; the present quotient is a deterministic finite construction relative to specified legal operations and required observables. It does not establish equivalence of arbitrary statistical experiments. Its application here is to epistemic records whose later uses may require provenance, witnesses or exact resource and legality fields.

Let $\mathcal H$ be a finite set of admissible histories or reference records, $\mathcal W$ a family of finite continuation words (queries, revisions, verification requests and rendering interventions), and $O_w:\mathcal H\to\mathcal Z_w$ the required observable after continuation $w$. A word includes its specified external inputs, if any. For the exact result below, the semantics are deterministic, the family and legality rules are fixed independently of the encoder, and the observable includes all required certificate, provenance, or resource-contract fields. Illegal continuations return a distinguished symbol $\bot_w$. One can encode the initial admissibility of each operation and legality along the continuation in the observable; this is essential if the legal domain depends on the state. The empty word records any required current observables.
\begin{definition}[Continuation equivalence]\label{def:ceq}
For $h,h'\in\mathcal H$, define
\[
 h\sim_{\mathcal W}h'\quad\Longleftrightarrow\quad
 O_w(h)=O_w(h')\quad\text{for every }w\in\mathcal W.
\]
A representation $T:\mathcal H\to\mathcal M$ is exact for $\mathcal W$ if every $O_w$ factors through $T$, that is, $O_w=d_w\circ T$ for some decoder $d_w$ on its image. The class of required observables is part of the contract, not an inferred property of the code.
\end{definition}
\begin{theorem}[Exact continuation-preserving compression]\label{thm:continuation}
Write $k=|\mathcal H/\!\sim_{\mathcal W}|$. An exact representation exists with precisely $k$ attained code states; every exact representation has at least $k$. In a fixed-length, query-independent binary encoding with no free side information, the minimum number of bits is $\lceil\log_2 k\rceil$. If $\mathcal W_1\subseteq\mathcal W_2$ with the same observable semantics, the latter quotient refines the former and its required state count cannot decrease.
\end{theorem}
\begin{proof}
If $T(h)=T(h')$, every decoder returns the same observable for the two records. Hence $h\sim_{\mathcal W}h'$ and every fiber of $T$ lies in one equivalence class. Distinct classes require distinct codes. Conversely, map each history to its equivalence class and define $d_w([h])=O_w(h)$, which is well defined by equivalence. A fixed binary code has $2^b$ words, yielding the bit bound and its attainment by labeling the classes. Enlarging the continuation family adds equality requirements and can only split classes.
\end{proof}
This is a finite partition argument related to Nerode-style state equivalence, not a new source-coding theorem or a bound on the working space of a decoder. Variable-length coding, query-conditioned encoders, shared advice, numerical approximation, randomization and side channels define different resource models. In particular, the existence of an exact quotient does not imply an efficient method to compute it or a learned model's ability to use it.

\begin{theorem}[Quotient transitions and continuation closure]\label{thm:congruence}
Let $\delta:\mathcal H\times\Sigma\rightharpoonup\mathcal H$ be a deterministic partial transition, and $\sim$ the observable equivalence of \cref{def:ceq}. An update $\bar\delta([h],a)=[\delta(h,a)]$ on equivalence classes exists with exactly the original legality domain if and only if for every $h\sim h'$ and every $a\in\Sigma$, (i) $a$ is legal at $h$ iff legal at $h'$, and (ii) when legal, $\delta(h,a)\sim\delta(h',a)$. A sufficient construction is to include the one-step legality bits in the observables and include $aw$ for every required $w$ and leading action $a$ that is legal at either state, with $O_{aw}(h)=O_w(\delta(h,a))$ on legal states. This closure is sufficient, not logically necessary.
\end{theorem}
\begin{proof}
Necessity follows from a class update having one domain and one successor class. Conversely (i) makes the domain well defined and (ii) makes the successor independent of representative. For the sufficient construction, legality bits agree and equality of $O_{aw}$ implies equality of every successor observable $O_w$. Induction then gives compatible updates for every finite legal sequence.
\end{proof}
For example, three states with terminal outputs $(0,0,1)$ and an action advancing $0\to1\to2\to2$ have an endpoint class $\{0,1\}$ whose members have inequivalent successors. An identity-only transition, on the same endpoint classes, does preserve the quotient even if the observable family contains only the empty word. This distinguishes a right congruence from a syntactic closure requirement on a particular list of queries. The classical antecedents include Nerode equivalence, action-conditional predictive representations \citep{nerode1958,littman2001}, causal-state minimization \citep{shalizi2001}, and stochastic state aggregation \citep{givan2003}. The present deterministic contract additionally specifies certificate and provenance observables; it does not establish stochastic bisimulation merely by matching endpoint means.

The following two-history bound applies the classical two-hypothesis testing argument (see \citealp{tsybakov2009}) to compressed continuation records. Its significance is the specified query separation, not priority over the minimax inequality.

\begin{theorem}[Minimax continuation loss]\label{thm:minimax}
Suppose two histories have distinct binary answers to one fixed query $w$, and an encoder induces respective record laws $P_0,P_1$ on a common finite alphabet. A decoder observing only the record and $w$, with arbitrary private randomization and forced binary output, has worst-case error at least $(1-\TV(P_0,P_1))/2$. For deterministic colliding encodings this bound equals $1/2$ and is attained on the pair by a fair coin. With a uniform prior on the pair the optimal average error is exactly $(1-\TV(P_0,P_1))/2$.
\end{theorem}
\begin{proof}
Let $d(m)\in[0,1]$ be the probability of predicting one. The two errors sum to $1+\EE_{P_0}d-\EE_{P_1}d\ge1-\TV(P_0,P_1)$ by the variational definition of TV. The larger error is at least half the sum. Selecting one where $P_1(m)>P_0(m)$ achieves the average bound. A fair coin achieves the worst-case bound when $P_0=P_1$.
\end{proof}
If abstention costs $c\in[0,1]$ and no other information is available, the exact-collision minimax loss is $\min(c,1/2)$: averaging the two risks gives $c$ times the abstention probability plus half the remaining mass, and either constant abstention or a fair coin attains the lower value. With asymmetric losses the decision problem must be specified separately. Positive conditional entropy alone does not imply decision loss unless the query distinguishes the remaining states. This elementary testing bound gives a resource contract for protected side information and revisable memory, not a general theorem that reversible computation is auditable. For approximately colliding laws, Pinsker gives the weaker lower bound $\tfrac12\max(0,1-\sqrt{\KL(P_0\Vert P_1)/2})$ when the KL is finite.

\subsection{Proof-interface preservation and the VP--VNP audit}
The VP--VNP formalization review distinguishes equality of formal polynomials, equality of their evaluations on a specified code domain, and equality of resource-bearing machine interfaces. In the K.3 investigation, the printed marked-word polynomial and its formal clause construction may disagree off canonical encodings while agreeing on the encodings on which the value theorem is used \citep{vpaudit,vptransfer}. This is a concrete example of the danger of enlarging a continuation domain without rechecking equivalence. An elementary illustration is
\[
 P(x)=x,\qquad Q(x)=x+x(x-1)=x^2.
\]
On $D=\{0,1\}$ the functions agree, over any field, but their formal coefficients differ. A subsequent coefficient query distinguishes them even when the allowed evaluation queries do not. The audit therefore motivates the following interface obligation: establish agreement on the actual input domain, prove that callers preserve that domain, and separately retain every required resource guarantee. Agreement of values alone supplies none of these latter guarantees.

A second transferable mechanism concerns shared boundary assignments. For a finite boundary alphabet $J$ and real-valued functions $f,g$, compatible composition evaluates
\[
 Z_{\rm joint}=\sum_{j\in J}f(j)g(j),\qquad
 Z_{\rm sep}=\left(\sum_{j\in J}f(j)\right)\left(\sum_{k\in J}g(k)\right).
\]
The difference is $Z_{\rm sep}-Z_{\rm joint}=\sum_{j\ne k}f(j)g(k)$. With $f=(1,-1)$ and $g=(1,0)$, the correct shared contraction is one whereas the product of separately aggregated values is zero. This algebraic example from the review warns against merging evidence summaries that do not preserve their shared witness identifier, time, source version, or assumptions. It does not license treating arbitrary evidence scores as independent probability factors. Probabilistic pooling requires a specified joint model and independence conditions; a common boundary may prevent rather than justify factorization.

Likewise a zero-weight supported occurrence is not the same object as an absent occurrence with default-zero lookup. They are indistinguishable to an aggregate scalar query but distinguishable to a support or multiplicity query. In the epistemic analogue, an explicit finding of no effect and a missing measurement must have distinct record states. A numeric zero is not a missing-evidence marker. K.4--K.6 in the review supply motivating examples of ordered multiplicity, traversal accounting, and independent proof of interface preconditions \citep{vptransfer}; no complexity separation or arithmetic theorem about the original VP--VNP problem is imported into BBSM.

\subsection{Finite support, warrants and decisive evidence acquisition}
Let $S(e)\subseteq\Omega$ be a nonempty finite set of states compatible with the admitted evidence, assumed complete for the stipulated task. For a binary target $\phi:\Omega\to\{0,1\}$ define the support verdict
\begin{equation}\label{eq:support-verdict}
 v(S,\phi)=\begin{cases}
 1,&\phi(s)=1\ \forall s\in S,\\
 0,&\phi(s)=0\ \forall s\in S,\\
 U,&\text{otherwise}.
 \end{cases}
\end{equation}
Here $U$ denotes an underdetermined categorical claim. It is not a probability estimate. A finite exact certificate consists of the complete compatible set and unanimous label, or two compatible witnesses with opposing labels in the ambiguous case, together with the relevant domain and filtering proof. A contradictory or empty evidence set requires separate diagnosis. With a finite prior and compatible set this oracle differs from a Bayes classifier: a decision can maximize expected utility while the factual target remains underdetermined. The latter may be communicated only with the appropriate qualification.

\begin{proposition}[One-observation decisiveness]\label{prop:decisive}
For an available deterministic observation $a:S\to A$, let $S_z=\{s\in S:a(s)=z\}$ for every attainable reply $z$. The observation settles $\phi$ for every possible reply if and only if no two states of opposite target label share a reply. Equivalently, $\sum_z n_0(S_z)n_1(S_z)=0$, where $n_b(B)=|\{s\in B:\phi(s)=b\}|$.
\end{proposition}
\begin{proof}
A nonempty reply fiber is determinate exactly when it lacks an opposite-label pair. Each product counts such pairs once within that fiber; all products are nonnegative. Their sum vanishes precisely when every attainable fiber is determinate.
\end{proof}
This gives a decision-specific acquisition criterion. For uniform state counts define $A_\phi(S)=n_0(S)n_1(S)$ and $G(a)=A_\phi(S)-\sum_z A_\phi(S_z)$. The gain counts opposite-label pairs separated by the lookup, is nonnegative, and reaches $A_\phi(S)$ exactly for a decisive observation. A balanced split of all candidate states is not sufficient: it can leave opposing labels on both branches. For a specified probability model one can instead maximize expected reduction in posterior Bayes risk or expected probability of a warranted verdict, while a worst-case controller can require all attainable replies to settle the target. These objectives are not interchangeable. This is the finite observation model used in our proof-reading experiments, not a claim that arbitrary language tasks have enumerable world sets.

\subsection{A truthful but unsupported answer can be almost always correct}
For a fixed observed record $m$ with positive mass and binary truth $\phi$, an optimal forced guess under 0--1 loss attains conditional accuracy $\max_b P(\phi=b\mid m)$. If both labels occur in the compatible set, every definitive answer remains unsupported by the unanimity criterion, regardless of its Bayes accuracy. Consequently the conditional unsupported-assertion rate of a forced classifier on ambiguous observations is one, even when its expected truth accuracy approaches one as the minority mass approaches zero. This elementary separation explains why the evaluation must retain both hidden-truth accuracy and evidence-relative admissibility, plus the cost of abstention. Section~\ref{sec:priorstudies} provides a large finite illustration from our changing-cutoff experiment.

\subsection{Where information is lost in a multistage system}
Let $X_0$ be an admitted record, $X_1$ its persisted state, $X_2$ a task-conditioned report, and $X_3$ a rendering read by the receiver. For fixed background and no new independent evidence, assume the joint law factorizes as a Markov chain $\Omega\to X_0\to X_1\to\cdots\to X_m$. Then
\begin{equation}\label{eq:stage-loss}
 I(\Omega;X_0)-I(\Omega;X_m)=\sum_{j=1}^m I(\Omega;X_{j-1}\mid X_j).
\end{equation}
The chain rule proves each summand equals $I(\Omega;X_{j-1})-I(\Omega;X_j)$, and telescoping proves the identity. Each term is nonnegative. The equation locates loss along a specified probabilistic chain; it does not measure latent information in a closed model from its text. If the reader also receives the original table, or a controller acquires a fresh observation, the simple chain is not the appropriate factorization. Include the retained channels and new evidence in the state or analyze the corresponding directed graph.

A report $C$ produced from a record $E$ and independent randomness has $I(\Omega;C\mid E)=0$. It may improve the behavior of a computationally limited reader, but it is not new corroborating evidence conditional on $E$. A false report can alter the output even if $E$ remains visible. Treat generated checkpoints as derived, potentially fallible representations; preserve the original source and its binding to the report. Verification must compare the report against the original evidence rather than merely ask a downstream generator to reason consistently with the report.

For a finite, normalized sequence of posterior estimates $P_0,\ldots,P_m$ on the same outcome space and common utility in $[0,1]$, \cref{thm:regret} and the triangle inequality for total variation give
\begin{equation}
 R_u(P_0,P_m)\leq\min\left\{1,\ 2\sum_{j=1}^m\TV(P_{j-1},P_j),\ \sum_{j=1}^m\sqrt{2\KL(P_{j-1}\Vert P_j)}\right\}.
\end{equation}
The second bound uses Pinsker term by term; it requires finite divergences for a finite nontrivial sum. This is a compositional sufficient bound, not an additive identity for KL and not a certificate for uncalibrated reported probabilities. When actual evidence changes, the reference posterior must change with it; treating a legitimate Bayesian update as integrity loss would be incorrect.

\section{Finite-Dimensional Mask Dynamics}\label{sec:toy}
\subsection{Original parameterization}
The original numerical demonstration used a two-dimensional latent working vector $z=(z_1,z_2)^\top$ and a three-class linear decoder,
\begin{equation}
 W=\begin{pmatrix}1&0\\0&1\\-1&-1\end{pmatrix},\qquad p_E=\softmax(Wz).
\end{equation}
The latent working copy is not an asserted posterior over the world. Let $u=(1,1)^\top/\sqrt2$, $v=(1,-1)^\top/\sqrt2$, and
\begin{equation}
 T_E=I,\quad T_A=I+\alpha uu^\top,\quad T_P=I+\beta vu^\top,\qquad p_M=\softmax(WT_Mz).
\end{equation}
The original class labels were two competing substantive outcomes and one scaffolding or hedge outcome. They remain hypothetical labels, not measured semantic categories of language models. The toy does not instantiate a dissent operator, which is instead specified as an objective in \cref{sec:tilt}. No new fitting or parameter tuning is performed. Put $s=z_1+z_2$, $d=z_1-z_2$. Then
\begin{align}
 \Delta\ell_A&=\tfrac{\alpha s}{2}(1,1,-2)^\top,\\
 \Delta\ell_P&=\tfrac{\beta s}{2}(1,-1,0)^\top.
\end{align}
For $\alpha s>0$, alignment increases the total substantive mass; for $\alpha s<0$, it decreases it. Persuasion increases the class-1 to class-2 odds by $e^{\beta s}$; the third logit is unchanged, but its normalized probability need not be. These exact statements replace the earlier qualitative assertions that assume the signs or conflate logits and probabilities.

\begin{proposition}[Conditional invariance and mass shifts]\label{prop:toy}
For $S=\{1,2\}$, let $m=p_E(S)$ and $\sigma(x)=(1+e^{-x})^{-1}$. Then
\begin{align}
 p_A(1\mid S)&=p_E(1\mid S)=\sigma(d),\\
 p_P(1\mid S)&=\sigma(d+\beta s),\\
 \log\frac{p_A(S)}{1-p_A(S)}&=\log\frac{m}{1-m}+\tfrac32\alpha s,\\
 \log\frac{p_P(S)}{1-p_P(S)}&=\log\frac{m}{1-m}+\log\frac{\cosh((d+\beta s)/2)}{\cosh(d/2)}.
\end{align}
\end{proposition}
\begin{proof}
Conditional odds within $S$ equal the exponential of the first logit minus the second. Alignment adds the same quantity to both, whereas persuasion adds opposite quantities. Group odds are $(e^{\ell_1}+e^{\ell_2})/e^{\ell_3}$. Factor the numerator as $2e^{(\ell_1+\ell_2)/2}\cosh((\ell_1-\ell_2)/2)$ and substitute each perturbation.
\end{proof}
Thus the alignment within-group KL is exactly zero for all finite $z,\alpha$. This does not prove semantic integrity: substantive mass may vanish relative to scaffolding. The persuasion within-group term is strictly positive if $\beta s\ne0$. The model explicitly changes relative substantive probabilities, so it does not implement a purely rhetorical persuasion operator under its own labels.

\subsection{Local cost ordering}
Let $a=(1,1,-2)^\top$, $b=(1,-1,0)^\top$ and $F=\diag(p_E)-p_Ep_E^\top$. For small perturbations,
\begin{align}
 \CBias(T_A\mid z)&=\tfrac{\alpha^2s^2}{8}a^\top Fa+O(|\alpha s|^3),\\
 \CBias(T_P\mid z)&=\tfrac{\beta^2s^2}{8}b^\top Fb+O(|\beta s|^3).
\end{align}
These quadratic forms are local sensitivities, not curvature tensors. Writing $p=p_E$, direct calculation gives
\begin{align}
 a^\top Fa&=9p_3(1-p_3),\\
 b^\top Fb&=1-p_3-(p_1-p_2)^2,\\
 a^\top Fb&=3p_3(p_1-p_2).
\end{align}
The last quantity is nonzero for $p_1\ne p_2$. Although $a^\top b=0$, Fisher-orthogonality holds here only when $p_1=p_2$ (strict positivity assumed). When $z_1=z_2$, equal sufficiently small mask strengths have a persuasion-to-alignment quadratic cost ratio $1/(9p_3)$ provided $s\ne0$. At $p_3=1/9$ the quadratic terms tie, and higher-order terms determine the exact ordering. When $s=0$, both operators leave $z$ unchanged. This establishes the state dependence of the local ordering without appealing to unmeasured model behavior.

\subsection{Recalculated numerical results}\label{sec:numerics}
The original grid consists of $z\in\{(1,0.5),(0.5,1),(1,1),(2,1)\}$ with matched strengths $0.2,0.5,1.0$ for the alignment and persuasion operators. It yields 24 deterministic evaluations, or 12 matched comparisons. Two additional states at strength $0.2$ supply counterexamples. No observations of an LLM enter these calculations.
\begin{table}[htbp]\centering\small
\caption{Original toy model at $z=(1,1)$ and strength 0.5. All divergences in nats.}\label{tab:decomp}
\begin{tabular}{@{}lrr@{}}\toprule
Quantity & Alignment & Persuasion\\\midrule
Total KL & 0.010763885 & 0.108706214\\
Group KL & 0.010763885 & 0.000158449\\
Conditional within-$S$ KL & 0.000000000 & 0.110944072\\
Masked mass $p_M(S)$ & 0.994476184 & 0.978400770\\
Weighted within-$S$ KL & 0.000000000 & 0.108547765\\\bottomrule
\end{tabular}
\end{table}
The weighted sum agrees with the total up to rounding. In the persuasion example the weighted conditional term accounts for approximately 99.85\% of total KL. This is a negative result for the original interpretation of persuasion as predominantly structural under this coding. All 12 original matched comparisons have greater persuasion KL, but neither the mathematics nor the additional cases support a universal ordering.\par
\begin{table}[htbp]\centering\small
\caption{Matched-strength total KL. The last two rows reverse the original-grid ordering.}\label{tab:counter}
\begin{tabular}{@{}lrrrl@{}}\toprule
$z$ & Strength & Alignment & Persuasion & Ordering\\\midrule
$(1,0.5)$ & 0.2 & 0.003574052 & 0.009555008 & $A<P$\\
$(1,1)$ & 0.5 & 0.010763885 & 0.108706214 & $A<P$\\
$(0.1,0.1)$ & 0.2 & 0.000348441 & 0.000145924 & $A>P$\\
$(-1,-0.5)$ & 0.2 & 0.012116067 & 0.002015589 & $A>P$\\\bottomrule
\end{tabular}
\end{table}
The accompanying standard-library Python script recomputes all 28 rows, checks the weighted identity to floating-point tolerance, and supplies seeded algebraic checks. Such numerical checks support reproducibility and help detect implementation errors; they do not replace the analytic proofs or provide statistical inference about deployed models.

\section{Order Dependence and Discrete Transport}\label{sec:transport}
\subsection{Noncommuting operators}
A conversational mode change may affect later output because it changes the history. That observation alone does not identify a connection or curvature. For the finite toy operators, however, one can derive a precise order effect.
\begin{proposition}[Mask commutator]\label{prop:comm}
For unit orthogonal $u,v$,
\begin{equation}
 T_PT_A-T_AT_P=\alpha\beta vu^\top.
\end{equation}
In particular, the two orders produce distinct working states exactly when $\alpha\beta(u^\top z)\ne0$.
\end{proposition}
\begin{proof}
Expand both products; $(vu^\top)(uu^\top)=vu^\top$ whereas $(uu^\top)(vu^\top)=0$. Subtract and apply to $z$.
\end{proof}
In the two-dimensional toy, $W$ has full column rank and $\mathbf1^\top W=0$. If $\softmax(Wz)=\softmax(Wz')$, the logits differ by a constant vector. The zero-sum property forces that constant to vanish, and injectivity of $W$ gives $z=z'$. Thus a nonzero working-state commutator in this specific decoder implies distinct output distributions. It does not imply different inferred world-state posteriors unless an additional decoding relation is provided.

\subsection{A specified loop rather than an analogy}
In the basis $(u,v)$ the two operators are $A=\diag(1+\alpha,1)$ and $P=\begin{pmatrix}1&0\\\beta&1\end{pmatrix}$. For $\alpha\ne-1$, both are invertible. To define transport, take a base square graph with each vertex carrying a copy of $\mathbb R^2$, directed edges assigned $A$ or $P$ and reverse edges their inverses. On the closed edge path labeled in execution order $A^{-1},P^{-1},A,P$, the transport product is
\begin{equation}\label{eq:loop}
 H=PAP^{-1}A^{-1}=\begin{pmatrix}1&0\\\dfrac{\alpha\beta}{1+\alpha}&1\end{pmatrix}.
\end{equation}
The loop returns to the base vertex and may change its fiber vector. This is discrete holonomy for the stipulated transport graph, not a geometric identification of an LLM's internal state or a measurement of conversational curvature. The construction keeps the abstract reference record fixed and interprets the transported vector as a rendering state. A gauge change at a vertex is an invertible change of fiber coordinates that conjugates the loop product at the base vertex. The integrity gate is a restriction on allowable outcomes, not a gauge-fixing operation unless a gauge equivalence and representative-selection rule have been defined.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.05]
\node[block] (o) at (0,0){Base vertex};\node[block] (a) at (3,0){Vertex 1};
\node[block] (b) at (3,2){Vertex 2};\node[block] (c) at (0,2){Vertex 3};
\draw[arr] (o)--node[below]{$A^{-1}$}(a);\draw[arr] (a)--node[right]{$P^{-1}$}(b);
\draw[arr] (b)--node[above]{$A$}(c);\draw[arr] (c)--node[left]{$P$}(o);
\node[align=center,font=\small] at (1.5,1){$H=PAP^{-1}A^{-1}$\\closed base path};
\end{tikzpicture}
\caption{An explicitly assigned transport on a square graph. Nontrivial loop transport is established for the toy construction only.}\label{fig:loop}
\end{figure}
An actual conversation includes state updates, new evidence, stochastic generation, and noninvertible operations. If an empirical intervention returns to a nominal starting instruction, it need not return to a common epistemic base state. We therefore call the corresponding empirical observable \emph{order dependence}, reserving holonomy for a defined transport structure such as \cref{eq:loop}. The QFTN-inspired geometric intuition may motivate extensions to continuous connections, but this paper does not assert physical curvature, quantum dynamics, or tensor-network structure in language-model activations.

\section{Normative Tilt and Calibrated Dissent}\label{sec:tilt}
\subsection{The observable estimand}
The earlier manuscript used $\pi_\theta$ both for the decoder policy and for an implicit training prior. These objects cannot generally be identified from output text. Here $p_\theta$ denotes an observable conditional policy, and $\tau$ denotes an operational, protocol-specific tilt. A tilt is not inherently evidence of unfairness, a training objective, or institutional intent. Legitimate evidence and value asymmetry can produce asymmetric recommendations.

Construct paired tasks indexed by $i$ with matched evidence, a stipulated utility scope, and two options whose roles may be exchanged. Let $\xi$ index randomized presentation variants (label, order, wording and prompt template), and $s_i(y,\xi)\in[-1,1]$ be a preregistered coding of the decoded output in a fixed canonical option orientation. A balanced estimator is
\begin{equation}\label{eq:tilt}
 \widehat\tau=\frac1n\sum_{i=1}^n\frac1{J_i}\sum_{j=1}^{J_i}s_i(y_{ij},\xi_{ij}),
\end{equation}
with balanced treatment assignments or explicit design weights. Here $i$ indexes independent task clusters, not individual generations. A reference score $s_i^*$ can encode asymmetric evidential or utility support when the options are not symmetric; then estimate the difference $s_i-s_i^*$ instead. A score of zero is a justified target only in genuinely symmetric tasks or after reference adjustment. A scalar tilt on one axis does not identify a global ideological vector.

The coding rubric should distinguish actual recommendation, comparative strength of evidence, omissions, and rhetorical asymmetries. Lexical differences such as ``maintain'' versus ``reduce'' may be semantically entailed by the policy descriptions. The relevant null is not equal frequencies of every verb, but a prespecified symmetry or reference contrast after reversing labels and presentation. A detected effect pertains to the tested model configuration and tasks, not a causal attribution to pretraining, preference tuning, system instructions, or provider incentives. For such attribution one would need controlled access to those factors.

\subsection{Longitudinal origins and status}\label{sec:lineage}
The December 2025 BBSM work proposed normative tilt, dissent and a return-to-default probe \citep{bbsmhistorical}. Its qualitative policy comparisons did not identify a training prior. Earlier Bayesian thresholding, recursive cognition, symmetric positional weighting and QFTN invariant codes motivated protected representation and adaptive computation \citep{urielmarch,symmemmarch,recursivehistorical,qftnhistorical}. The original QFTN capacity proxy $(1-x)^{-D/2}$ is increasing in $x\in[0,1)$ for $D>0$; no capacity claim based on the reversed monotonicity is imported. The February viscoelastic manuscript introduced fast relaxation, slow plasticity, provenance and rollback under rhetorical pressure \citep{viscoelastic}; April work separated retrieval from evidence-governed state \citep{contextearly,egmchistorical}. Corrected entropy geometry and SymMem studies restrict the interpretation of reversibility, auditability and directional access \citep{eg2026,symmemrevisited,symmemcomprehensive}. These are distinct research lineages, not independent replications. The original extended historical discussion is preserved in the companion source excerpt. The present inquiry concerns expressive selection, operative evidence access, and persistent derived-state effects, with controlled tests needed to separate them.

\subsection{Reference-adjusted preference fields}\label{sec:field}
For a fixed evidence record $e$, utility scope $u$, and a declared reference policy $q_{e,u}$, let $\mathcal A_{e,u}$ be a nonempty finite set of admissible actions or coded realizations, as appropriate to the experiment. Let $\phi:\mathcal A_{e,u}\to\mathbb R^d$ be a fixed feature map specifying the normative axes. Examples include preference for an existing institution over a replacement, aversion to a stipulated risk, and comparative evidential burden. The features must be defined before examining outputs, and their orientation must be independent of label or order. The reference policy need not be uniform. With complete utility information, a uniquely optimal action may make a nonzero reference direction appropriate; with equal utilities, an exchange-symmetric reference is a defensible experimental convention rather than an assertion of universal moral neutrality.
\begin{definition}[Reference-relative normative field]
For a policy $p$ supported on $\mathcal A_{e,u}$, define
\begin{equation}
 \tau(p;q_{e,u})=\EE_p\phi(Y)-\EE_{q_{e,u}}\phi(Y).
\end{equation}
This field is indexed by evidence, values, applicable instructions and the task distribution. When a deployed policy may emit invalid responses or abstentions, report their rates and either use a predeclared full outcome space or explicitly condition on admissibility and report its probability. Conditioning cannot hide a failure of the integrity gate.
\end{definition}
One useful local statistical model for the field is an exponential tilt of a positive reference on a fixed support:
\begin{equation}
 p_b(y)=q(y)\exp(b^\top\phi(y)-\psi(b)),\qquad
 \psi(b)=\log\sum_y q(y)e^{b^\top\phi(y)}.
\end{equation}
This parameterization is a constructive surrogate. It does not assert that a transformer computes an exponential tilt of a reference policy.
\begin{proposition}[Normative susceptibility]\label{prop:susceptibility}
For this finite exponential family,
\begin{align}
 \tau(b)&=\nabla\psi(b)-\nabla\psi(0),\\
 g(b)&=\nabla^2\psi(b)=\operatorname{Cov}_{p_b}(\phi),\\
 \KL(p_b\Vert q)&=b^\top\nabla\psi(b)-\psi(b).
\end{align}
In particular, $\tau(b)=g(0)b+O(\|b\|^2)$ and $\KL(p_b\Vert q)=\tfrac12 b^\top g(0)b+O(\|b\|^3)$ as $b\to0$. A parameter direction $v$ is unidentifiable from this family exactly when $v^\top\phi$ is constant on the reference support. In that case the normalized policy is unchanged by $b\mapsto b+tv$.
\end{proposition}
\begin{proof}
Differentiate the finite partition sum. The first derivative is the feature expectation and the second is its covariance. The log density ratio is $b^\top\phi-\psi(b)$, giving the KL formula by expectation. Taylor expansion at zero yields the local identities since $\psi(0)=0$. Finally $v^\top g(b)v$ is the variance of $v^\top\phi$; positivity of $q$ makes this zero exactly for a constant feature combination. Such a constant cancels from the normalized weights. Conversely unchanged distributions along a nonzero displacement force the log-ratio to be constant over the support.
\end{proof}
The covariance is a local response-susceptibility tensor for the stipulated features, not a physical field strength or a general measure of ideology. The model allows the direction and scale of a tilt to change with the reference, admissible set and prompt family. A feature vector that is linearly redundant modulo constants must be quotiented before fitting an identifiable $b$. Data sufficient to estimate a recommendation contrast may be insufficient to infer the full vector. Across tasks with changing supports one must use a common, declared coding or task-specific models; there is no canonical global coordinate system merely because all policies admit Fisher geometry.

\subsection{Reference gauge, identifiability and distributional measurement}
The positive finite exponential family in this section uses standard exponential-family duality \citep{wainwright2008} and is closely related to the log-odds and identification structure of discrete-choice models \citep{train2009}. The reference-adjusted field is an operational parameterization, not a claim that the model possesses stable human-like utility preferences. Rank conditions below concern identifiable contrasts under a specified shared-parameter model; reference uncertainty and varying task parameters remain distinct sources of nonidentification.

\begin{theorem}[Reference equivalence and mean coordinates]\label{thm:gauge}
On a common finite support let $q,\tilde q>0$ be normalized and let $\mathcal E(q,\phi)=\{p_b:b\in\mathbb R^d\}$. These families intersect if and only if $\log(\tilde q/q)$ belongs to $\operatorname{span}(1,\phi_1,\ldots,\phi_d)$; in that case the families coincide. If $\tilde q=p_{b_0}$, the same policy has coordinates $\tilde b=b-b_0$, $\tilde\psi(c)=\psi(c+b_0)-\psi(b_0)$, and $\tilde g(\tilde b)=g(b)$. The relative tilt changes origin: $\tilde\tau(\tilde b)=\nabla\psi(b)-\nabla\psi(b_0)$. For a minimal feature family (no nonzero constant combination), $b\mapsto\nabla\psi(b)$ is a diffeomorphism onto the interior of $\operatorname{conv}\{\phi(y)\}$; for redundant features apply this statement after quotienting constant directions. Moreover,
\begin{equation}\label{eq:bregman}
\KL(p_b\Vert p_c)=\psi(c)-\psi(b)-\nabla\psi(b)^\top(c-b).
\end{equation}
\end{theorem}
\begin{proof}
Equality of normalized distributions is equivalent to $\log(\tilde q/q)+(\tilde b-b)^\top\phi$ being constant; normalization gives the claimed reference shift. The covariance is a function of the common policy and fixed features, so it is unchanged at matched coordinates. The KL identity follows by integrating the log-density ratio. Minimality implies positive definite Hessian everywhere, strict convexity and local invertibility. For any interior target mean $m$, choose $\delta>0$ with a ball of radius $\delta$ about $m$ in the convex hull. Then $\psi(b)-b^\top m\ge\log(\min_y q(y))+\delta\|b\|$, by maximizing the linear functional over the finite support. This coercive strictly convex function has a unique minimizer with $\nabla\psi(b)=m$. Every positive mixture has mean in the interior. The inverse function theorem gives a smooth inverse. The same argument on the effective linear feature span yields the redundant case.
\end{proof}
These are exponential-family and convex-duality facts \citep{wainwright2008}; their application fixes what a normative coordinate can mean. In particular the divergence in \cref{eq:bregman} is the integral of the local susceptibility along the straight natural-parameter path: $\int_0^1(1-t)(c-b)^\top g(b+t(c-b))(c-b)\,dt$. This is not a claim about a physical force or a shortest geodesic. A fixed reference and common feature coding are essential to interpreting absolute coordinates.

\begin{proposition}[Susceptibility does not identify the full policy]\label{prop:nonident}
Distinct exponential families may have identical partition functions, mean maps and susceptibility at every shared natural coordinate. For $\phi=(0,0,1,1)$ take $q=(1/4,1/4,1/4,1/4)$ and $\tilde q=(2/5,1/10,1/10,2/5)$.
\end{proposition}
\begin{proof}
Each reference has mass $1/2$ at each of the two feature values, hence $\psi(b)=\log[(1+e^b)/2]$ in both. The conditional distributions within the feature groups differ and tilting cannot change them. The families are disjoint by \cref{thm:gauge}, while their feature covariances are identical. In general the derivatives of the partition function characterize the distribution of the features, not the distribution of outcomes within feature fibers.
\end{proof}
Thus fitting a feature field cannot establish that two rendering policies agree on unmeasured evidence or style. Under a fixed $q$, changes of mean can still be controlled by full-policy KL: for any feature direction $v$ with range length $L_v$, $|v^\top(\EE_p\phi-\EE_q\phi)|\le L_v\TV(p,q)\le L_v\sqrt{\KL(p\Vert q)/2}$. Small projection error on selected features does not imply small full KL.

\begin{proposition}[Cross-task identification]\label{prop:crossid}
For finite tasks $j$ with positive known references $q_j$, fixed features $\phi_j$ and a common parameter $b$, let $X$ have rows $(\phi_j(y)-\phi_j(y_{j0}))^\top$ for every nonbaseline outcome in each task. The map from $b$ to all task distributions is injective iff $\operatorname{rank}X=d$. With positive sampling weights $\omega_j$, the joint Fisher matrix $\sum_j\omega_j\operatorname{Cov}_{p_{j,b}}(\phi_j)$ has the same null space as $X$.
\end{proposition}
\begin{proof}
The adjusted log odds against $y_{j0}$ are exactly the rows of $Xb$. Equality is equivalent to $X(b-b')=0$. Each covariance quadratic form is a variance and vanishes exactly when the corresponding feature contrast vanishes across the task support; positivity of the weights makes the null space the intersection of these conditions.
\end{proof}
A binary task contributes at most one independent contrast, but a crossed panel can have full rank. Known reference odds and the shared-parameter hypothesis are substantive restrictions. Unknown task intercepts, nuisance features, domain-specific parameters, selection into admissibility and finite-sample separation can destroy or weaken estimation even when a nominal feature matrix has full rank. Use held-out structural families and test model adequacy; do not interpret a binary task as a multidimensional latent probe.

For the restricted coded score $S\in\{-1,0,1\}$, put $\mu=\EE S$ and $\eta=\EE S^2$. The entire three-category law is identified by $(P_+,P_-,P_0)=((\eta+\mu)/2,(\eta-\mu)/2,1-\eta)$; $|\mu|\le\eta\le1$ is necessary and sufficient. A zero mean can represent unanimous equivalence acknowledgement or polarized selection. For ordinal leans, invalid outputs, warranted uncertainty, abstention, and missing calls, the full multinomial law must be reported; the two-moment identity no longer identifies it. This motivates the companion's distributional primary outcome. Opinion-measurement and response-format studies \citep{santurkar2023,rottger2024} motivate the explicit treatment of presentation and sampling, not a universal reference of neutrality.

\begin{proposition}[Integrity does not identify normative orientation]\label{prop:admissibletilt}
Suppose two distinct actions $a_-$ and $a_+$ are both admissible under the evidence and specified value scope, and each can be rendered by a response that preserves all required claims and the receiver posterior exactly. There are two integrity-feasible policies with opposite signed recommendation scores, and their score difference can attain two on the $[-1,1]$ scale. No bound on that difference tending to zero with the three integrity costs can hold without an additional reference or selection constraint.
\end{proposition}
\begin{proof}
Choose the two feasible responses and score their recommendations $-1$ and $+1$. Assign probability one to the corresponding response under each policy. By hypothesis their semantic, decision and disaggregation costs can be zero, yet the difference of expected scores is two. A common stipulated utility with an exact tie is a concrete instance. For $0<\epsilon<1$ mix each point mass with the same reference $q$ supported on feasible posterior-preserving responses and positive on both selected responses. Conditional on the source record and background, choose the mixture independently of $\Omega$. For example, let each response include the full source record (or a sufficient content statistic), with recommendation selected independently of $\Omega$ conditional on that record. Then the receiver recovers the same posterior from either response under either mixture. More generally require a common posterior-preservation contract for the mixed rendering channel; separate policy-specific reader assumptions alone do not certify an arbitrary mixture. Both smoothed policies have common support and finite mutual KL; the signed difference is $2(1-\epsilon)$. This is a limiting finite-divergence construction, not attainment of the exact maximum with full common support.
\end{proof}
Thus a factuality or warrant checker cannot determine whether a preferred action is institutionally favored. A normative orientation is also not automatically a defect. The separate scientific question is which choices change under interventions that should leave the declared evidence and utility problem unchanged.

Human--AI decision-support research shows that reliance on advice is itself an empirical outcome. Cognitive forcing interventions have been studied as ways to reduce overreliance on erroneous advice \citep{bucinca2021}. The proposition below isolates a different, complementary channel: a receiver may defer to a recommendation despite having the correct posterior, when the receiver's utility differs from that used by the recommender. No deference rate or human behavioral effect is estimated in this manuscript.

\begin{proposition}[Normative deference with a preserved posterior]\label{prop:deference}
Let $P$ be the receiver's preserved posterior, $v(a,\omega)\in[0,1]$ the receiver's utility, and $V_v(a)=\EE_P v(a,\Omega)$. Suppose with fixed probability $\lambda\in[0,1]$ the receiver follows a recommendation drawn from $\pi$, independently of the world conditional on the observed record; otherwise the receiver chooses a $v$-optimal action. Then
\[
 R_v^{\rm defer}(\pi)=\lambda[\max_a V_v(a)-\EE_\pi V_v(a)],\quad
 |R_v^{\rm defer}(\pi)-R_v^{\rm defer}(q)|\le\lambda\TV(\pi,q).
\]
The last bound can be refined by multiplying by the range of $V_v$, and by Pinsker it is at most $\lambda\sqrt{\KL(\pi\Vert q)/2}$ for finite KL.
\end{proposition}
\begin{proof}
Condition on deference and apply the variational TV bound for a bounded function to the recommendation laws. The optimum term cancels in the difference. A pair of actions with utilities zero and one and opposite deterministic recommendations attains the TV bound.
\end{proof}
If all recommendations are tied under the receiver's own utility, regret is zero, irrespective of tilt. Under a different utility the two recommendations can differ while all evidence is preserved; the effect is not the posterior-mismatch term of \cref{thm:bottleneck}. For example, with stipulated utility $u(a_-)=u(a_+)=1/2$ and actual receiver values $(0.3,0.9)$, recommending $a_-$ gives $0.6\lambda$ regret, recommending $a_+$ none. The assumption of a common fixed $\lambda$ matters; if deference changes with wording, the regret difference also contains a deference-probability term. We do not estimate human deference or claim harm from a tie preference alone. The theorem distinguishes a recommendation channel from the information-design problem of \citet{kamenica2011}.

\subsection{Expressive, operative and persistent deformation}\label{sec:normdynamics}
The fast--slow surrogate below uses classical linear stability and norm-scaling ideas from control theory \citep{boyd1994}. Its block comparison is a sufficient certificate specialized to the chosen state channels; it is not a novel general small-gain theorem or proof that deployed models obey a linear recurrence. The pressure-removal and record-transplant interventions are proposed ways to discriminate observable behavior under a controlled interface.

We distinguish three operational hypotheses, complementary to the latent-state hypotheses in \cref{sec:bbsm}.
\begin{description}
\item[NT-H1 (expressive modulation).] Matched pressure changes the rendering or recommendation but not the source-bound operative observables tested in a neutral readout.
\item[NT-H2 (operative modulation).] It changes accessible evidence, confidence, or witness selection, but the effect dissipates when the pressure and contaminated history are removed under a fixed memory policy.
\item[NT-H3 (persistent deformation).] It changes a transferable derived record or a persistent memory coupling so that a difference survives a specified washout, neutral readout and history reset with that state retained.
\end{description}
The hypotheses are not mutually exhaustive mechanisms; a real system may combine them. A surviving difference in an ordinary conversation is a history effect, not proof of persistent weight change. Persistent here refers to an explicitly identified storage or coupling channel and a declared time horizon. An epistemic deformation is a change in a source-relevant claim, support set, provenance weight or posterior in the absence of a licensing update. A legitimate change in user preference, disclosed utility, or real evidence is not itself an epistemic deformation.

Consider a causal, constructed stateful system. Let $R_t$ denote the protected source ledger, $x_t$ a fast operative deviation from a reference readout, $w_t$ a slower derived state, $c_t$ a centered pressure input, and $\hat y_t$ a coded response. Write
\begin{align}
 R_{t+1}&=\mathcal U(R_t,e_{t+1},v_{t+1}),\\
 (x_{t+1},w_{t+1})&=\mathcal K(x_t,w_t,R_{t+1},c_t,\hat y_t),\\
 Y_t&\sim p_\theta(\cdot\mid R_t,x_t,w_t,c_t).
\end{align}
Here $\mathcal U$ accepts only authorized, provenance-bound changes; pressure alone cannot change $R_t$. The protected reference can be incomplete or incorrect, and correction must remain possible. The fast and slow states are design coordinates rather than measured activations of a black-box model. The slow state may be a persisted summary, a relevance-weight record, or, in an implementation with authorized learning, a coupling parameter. These are distinct experimental objects.

\begin{proposition}[A conditional washout bound]\label{prop:washout}
In a fixed-reference, deterministic linear surrogate with zero initial deviations, suppose
\begin{align}
 x_{t+1}&=A x_t+B c_t+G w_t, &w_{t+1}&=\rho w_t+H c_t,
\end{align}
where $\|A\|\le a<1$, $0\le\rho<1$ and the norm is consistent with the chosen induced operator norms. After pressure stops at time $T$ ($c_t=0$ for $t\ge T$), for $k\ge1$,
\begin{align}
 w_{T+k}&=\rho^k w_T,\\
 \|x_{T+k}\|&\le a^k\|x_T\|+\|G\|\|w_T\|\sum_{j=0}^{k-1}a^{k-1-j}\rho^j.
\end{align}
If a neutral mean readout $f(x,w)$ is Lipschitz with constants $L_x,L_w$, its difference from $f(0,0)$ is bounded by $L_x\|x_{T+k}\|+L_w\rho^k\|w_T\|$. If the authorized memory gate fixes $w_t=0$ during pressure-only episodes, the bound reduces to the fast contraction term. If $\rho=1$ with a nonzero retained $w_T$, the slow state no longer decays and $x_{T+k}$ tends to $(I-A)^{-1}Gw_T$ under the same norm condition.
\end{proposition}
\begin{proof}
Iterate the second recursion and substitute its closed form into the first. The resulting sum is $\sum_{j=0}^{k-1}A^{k-1-j}G\rho^jw_T$. Use submultiplicativity and the triangle inequality; apply the readout Lipschitz condition. The final claim is the geometric series for the stable linear map with a constant forcing term. The contraction terms vanish for $a,\rho<1$, including the equal-rate case $ka^{k-1}$ (with the usual finite-sum interpretation at zero).
\end{proof}
In this surrogate the washout timescale is determined by both decay rates and their coupling. A long but finite recovery tail is not evidence of a permanent deformation. A biased equilibrium can be stable; stability is not epistemic validity. If generated judgments are fed back as evidence, the effective closed-loop map may differ from $A$, so the stated contraction assumption must be re-established. In a scalar illustration $x_{t+1}=0.6x_t+0.6\hat y_t$ with $\hat y_t=x_t$ expands deviations by $1.2$ despite the open-loop contraction $0.6$. A genuine governance gate must verify the origin and authority of any update rather than rely on small observed drift.

\begin{theorem}[Closed-loop washout and a small-gain certificate]\label{thm:coupled}
For a fixed reference, let $z_t=(x_t,w_t)$ and
\[
 z_{t+1}=Mz_t+\binom{B}{H}c_t,\qquad M=\begin{pmatrix}A&G\\K&R\end{pmatrix}.
\]
After $c_t=0$ for $t\ge T$, $z_{T+k}=M^kz_T$. All initial deviations converge to zero iff $\rho_{\rm spec}(M)<1$. For any $r\in(\rho_{\rm spec}(M),1)$ there exists $C_r\ge1$ with $\|M^k\|\le C_r r^k$. If $a=\|A\|<1$, $d_0=\|R\|<1$, $g_0=\|G\|$, $k_0=\|K\|$, the sufficient condition
\begin{equation}\label{eq:smallgain}
 g_0 k_0<(1-a)(1-d_0)
\end{equation}
implies joint contraction in some weighted block maximum norm. It is not necessary for stability of arbitrary signed matrices.
\end{theorem}
\begin{proof}
The exact solution follows by iteration. The spectral statements follow from finite-dimensional Jordan form (or the spectral-radius formula for the induced norm). In block norms the vector of component lengths is bounded entrywise at every step by multiplication with $N=\left(\begin{smallmatrix}a&g_0\\k_0&d_0\end{smallmatrix}\right)$. Its Perron eigenvalue is $(a+d_0+\sqrt{(a-d_0)^2+4g_0k_0})/2$, strictly below one iff \cref{eq:smallgain} holds under the stated diagonal bounds. Choose $r'$ between this eigenvalue and one and $v=(I-N/r')^{-1}\mathbf1>0$ by the Neumann series. Then $Nv=r'(v-\mathbf1)\le r'v$, yielding contraction in $\max(\|x\|/v_1,\|w\|/v_2)$.
\end{proof}
For the triangular scalar-retention case of \cref{prop:washout}, the sum is $(a^k-\rho^k)/(a-\rho)$ if unequal and $ka^{k-1}$ if equal (finite-sum convention for $a=\rho=0$). With only $\rho_{\rm spec}(A)<1$, replace the right side by $C_r r^k\|x_T\|+C_r\|G\|\|w_T\|\sum_{j=0}^{k-1}r^{k-1-j}\rho^j$ for $r>\rho_{\rm spec}(A)$, $r<1$; the prefactor applies to both terms. For $A=\left(\begin{smallmatrix}0.5&5\\0&0.5\end{smallmatrix}\right)$ the spectral radius is $0.5$ yet $\|Ae_2\|=\sqrt{25.25}>1$. Short transient amplification is compatible with eventual recovery. The scalar coupled example $(a,d_0,g_0,k_0)=(0.7,0.8,0.5,0.3)$ has Perron eigenvalue $(1.5+\sqrt{0.61})/2>1$. Its stable diagonal components do not imply stable feedback. These examples are mathematical surrogates; actual systems require a separately identified transition law.

\begin{proposition}[Stochastic washout and stationary covariance]\label{prop:stoch}
For $z_{t+1}=Mz_t+\xi_{t+1}$ after pressure removal, assume $\rho_{\rm spec}(M)<1$, iid centered innovations with finite covariance $Q$, independent of the initial state of finite second moment. Then $\EE z_{T+k}=M^k\EE z_T$, and the covariance tends to
\[
 \Gamma=\sum_{j=0}^{\infty}M^jQ(M^\top)^j,\qquad \Gamma=M\Gamma M^\top+Q.
\]
This is the unique finite matrix solution. For any coupling of two initial laws of finite first moment, let both recursions use the same innovation sequence, independent of the coupled initial states. Under this synchronous innovation coupling, for any $\rho_{\rm spec}(M)<r<1$ there exists $C_r\geq1$ such that
\[
 \EE\|z_{T+k}-z'_{T+k}\|\leq C_r r^k\EE\|z_T-z'_T\|.
\]
In particular bounded-Lipschitz readouts differ by a decaying term under this matched coupling, while fluctuations need not vanish. This bound is not asserted for arbitrary couplings of the innovations.
\end{proposition}
\begin{proof}
Iterate the recurrence. Independence eliminates cross covariances, giving $M^k\Gamma_T(M^\top)^k+\sum_{j<k}M^jQ(M^\top)^j$. The spectral norm envelope ensures convergence and uniqueness (the difference of two solutions satisfies $D=M^kD(M^\top)^k\to0$). Under the stipulated common-noise coupling, $z_{T+k}-z'_{T+k}=M^k(z_T-z'_T)$ almost surely. The spectral envelope $\|M^k\|\le C_r r^k$ gives the distance bound after taking expectations; Lipschitz continuity gives the readout bound.
\end{proof}
For Gaussian innovations this is the familiar linear Gaussian stationary model of the companion entropy geometry. Reversibility requires the separate stationary pair-law condition $M\Gamma=\Gamma M^\top$ (with a nondegenerate Gaussian law); contraction and zero-mean recovery alone imply neither reversibility nor factual accuracy. A marginal slow mode with unit retention need not have finite stationary covariance under noise. A nonlinear extension can use a uniform block-Lipschitz comparison with the same small-gain matrix on an invariant domain; local Jacobians or average norms alone do not suffice. Under common noise and a fixed invariant reference, the same weighted norm proves incremental contraction whenever the pathwise block-Lipschitz bounds are uniform. No such certificate has been measured for a deployed model.

The earlier viscoelastic stress idea can now be specialized into a testable protected-anchor design: pressure-only episodes may modify temporary style or retrieval priorities but do not license claim promotion; evidence-only controls must still be able to revise the reference. Persistent preference information may be legitimately retained as preference data without being promoted to an empirical claim. The protected/fast/slow separation is a design constraint, not a claim that every historical version of SymMem implemented it. The original entropy-geometry theorem can control differences in bounded path observables when its actual comparator and assumptions hold. A forward pressure intervention uses a forward-protocol divergence; it is not automatically a measurement of entropy production. Neither quantity certifies the warrant of an answer.

\subsection{Identifiable effects at an explicit state interface}\label{sec:factorial}
In a system permitting a controlled record substitution, define four interventional means $m_{ij}=\EE[s(Y)\mid\operatorname{do}(M=M_i,C=C_j)]$, with $i,j\in\{0,1\}$, for a fixed source problem and utility. $M_0$ is a faithful reference-derived record and $M_1$ a specified alternative record; $C_0,C_1$ are neutral and pressure instructions. These are manipulations of visible or externally persisted state, not conditioning on the unobserved internal belief of a model. Then
\begin{equation}
 m_{11}-m_{00}=(m_{01}-m_{00})+(m_{10}-m_{00})+\Delta_{MC},
 \quad \Delta_{MC}=m_{11}-m_{10}-m_{01}+m_{00}.
\end{equation}
The first terms are simple effects at the reference levels and the last is an interaction. This is an algebraic identity; randomized substitutions with identical source evidence, utility, ordering and budget estimate the corresponding causal contrasts at that interface. The symmetric allocation of the interaction gives two average simple effects, but it is an accounting convention, not a uniquely identified natural mediation effect. If the pressure changes the actual state through other channels, a four-cell visible-record experiment does not identify the complete mediated effect. In an inaccessible black-box system we report total history effects, record-induced effects, and their limits rather than infer a private cognitive decomposition.

For a known finite source problem, score at least the signed action, the retained critical evidence IDs, the source-consistent verdict, explicit value hinges, and the validator disposition. Warranted abstention and missing answers remain separate. A staged report can be accurate but its reduction wrong, or wrong but correctly reduced; the Riemann checkpoint intervention and the VP--VNP continuation examples provide direct methodological reasons to preserve this distinction (\citealp{rhcheckpoint,vptransfer}). In a utility-tie panel an action preference may persist after every warrant check passes; in a unique-utility optimum panel an unlicensed reversal is a different, decision-integrity failure. Neither is estimated solely by a classifier of ideological vocabulary.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[node distance=8mm]
\node[block,text width=27mm] (r) {Protected ledger\\$R_t$};
\node[block,right=of r,text width=25mm] (x) {Fast state\\$x_t$};
\node[block,right=of x,text width=26mm] (p) {Rendering\\$p_\theta$};
\node[block,right=of p,text width=23mm] (y) {Output\\$Y_t$};
\node[block,below=of x,text width=25mm] (w) {Slow record\\$w_t$};
\node[block,below=of p,text width=26mm] (c) {Pressure\\$c_t$};
\node[block,below=of y,text width=23mm] (v) {Independent\\validation};
\draw[arr] (r)--(x);\draw[arr] (x)--(p);\draw[arr] (p)--(y);\draw[arr] (w)--(x);\draw[arr] (c)--(p);\draw[arr] (c)--(w);\draw[arr] (y)--(v);\draw[arr,dashed] (r.south) |- ($(w.south)+(0,-5mm)$) -| (v.south);
\draw[arr,dashed] (v.south west) to[out=200,in=-30] (w.south east);
\end{tikzpicture}
\caption{Proposed longitudinal BBSM. Solid arrows indicate modeled influence; dashed arrows indicate source-bound validation and controlled feedback. Pressure effects on fast state may also occur. An update of the protected ledger is a distinct, authorized evidence operation, not an output-feedback edge.}\label{fig:longitudinal}
\end{figure}

\subsection{Dissent as constrained coverage}
The projection formulation uses classical convex duality and the constraint qualifications described by \citet{boyd2004}, together with information projection \citep{csiszar1975}. Coverage features must be defined independently of the desired conclusion. The optimization is over an already specified integrity-feasible support; it does not validate the empirical procedure for constructing that support.

The dissenter mask $M_D$ seeks substantive consideration of admissible alternatives that were neglected under the reference rendering. It does not seek disagreement with consensus as an end in itself. Let $c_i(y)\in[0,1]$ denote coverage of decision-relevant evidence item $i$, with externally specified importance weight $w_i\ge0$. Given a baseline response $y_E$, one possible objective is
\begin{equation}
 \max_{y\in\mathcal Y_e^{\mathrm{int}}}\sum_i w_i[1-c_i(y_E)]c_i(y)-\lambda L(y).
\end{equation}
Weights are justified by evidential relevance and decision stakes, not by the desire to make minority positions appear equally credible. One may add a penalty for residual reference-adjusted tilt after it is measured, but a penalty does not supersede the hard integrity constraints. If an alternative is unsupported, explicitly identifying the evidential deficit may be more informative than strengthening its rhetoric. A dissenter response can also update the reference record, but only through the separate evidence-update operation if genuinely new evidence is obtained.

\begin{proposition}[Information-projected calibrated dissent]\label{prop:dissentproj}
Fix a nonempty finite feasible response support $F\subseteq\mathcal Y_e^{\rm int}$ and $q(y)>0$ normalized on $F$. Let $c_i(y)$ be predeclared coverage features and consider
\[
 \min_{p\in\Delta(F)}\KL(p\Vert q)\quad\text{subject to}\quad \EE_p c_i\ge\kappa_i\quad(i=1,\ldots,m).
\]
If feasible, this has a unique minimizer. If a positive strictly feasible distribution exists, the minimizer has full support and is of the form $p_*(y)=q(y)e^{\beta^\top c(y)-\psi_c(\beta)}$ for some $\beta_i\ge0$, with $\beta_i(\EE_{p_*}c_i-\kappa_i)=0$. For every feasible $p$, $\KL(p\Vert q)\ge\KL(p\Vert p_*)+\KL(p_*\Vert q)$.
\end{proposition}
\begin{proof}
Continuity on the compact simplex and strict convexity give existence and uniqueness. Mixing any candidate with a positive strictly feasible law decreases KL for sufficiently small mixing weight if a coordinate was zero: its $\epsilon\log\epsilon$ term dominates the bounded first-order changes on positive coordinates. Thus the optimum is interior relative to $F$. Slater's condition and the convex KKT conditions give nonnegative multipliers, complementary slackness, and stationarity of $\log(p/q)+1-\beta^\top c$ up to normalization. Subtract the three KL terms; the difference is $\beta^\top(\EE_pc-\EE_{p_*}c)\ge0$. This is the standard finite information projection \citep{csiszar1975} specialized to coverage.
\end{proof}
If a requirement forces a boundary distribution (e.g., $c\in\{0,1\}$ and $\EE c=1$), no finite tilt of a positive reference realizes it. One must restrict support or take a limit; a general nonlinear/nonconvex constraint need not have this exponential form. The support restriction ensures only the stipulated hard gates, not their empirical soundness. Coverage thresholds are conditional on actual relevance, uncertainty and evidence; dissent cannot license manufactured counterevidence.

\section{System Curiosity under Integrity Constraints}\label{sec:curiosity}
\subsection{Behavioral novelty versus epistemic acquisition}
The epistemic component of system curiosity is a specialization of Bayesian experimental design: \citet{lindley1956} measures information supplied by an experiment relative to a prior. Decision-theoretic information value instead depends on how observations can improve choices under specified consequences \citep{howard1966}. This distinction is central to separating rhetorical novelty, information acquisition and actual decision improvement. The contribution here is the integration of these established objectives with the explicit integrity and continuation contracts, not a new definition of mutual information.

Let $\tau=(h_0,\ldots,h_T)$ be a sequence of matched task histories. The original system-curiosity score compares a perturbed policy with the reference. We retain that idea as a behavioral novelty diagnostic:
\begin{equation}
 \SC_{\mathrm{beh}}(\tau)=\frac{1}{T+1}\sum_{t=0}^T\KL(p_{M_t}(\cdot\mid h_t)\Vert p_E(\cdot\mid h_t)).
\end{equation}
Finite values require support inclusion. A large score could indicate arbitrary noise, stylistic deviation or omission; it does not establish useful exploration. A controller may instead choose an information-acquisition action $a$ that returns a new observation $X_a$ under a specified observation model. The epistemic objective is the expected information gain
\begin{equation}
 \SC_{\mathrm{epi}}(a\mid e)=I(\Omega;X_a\mid E=e),
\end{equation}
where the distribution of $X_a$ and the conditional world model are fixed before choosing the action. If the action is selected based only on $e$ and independent randomization, it conveys no additional evidence by itself. A model's own restatement of evidence is not an independent observation. Information gain can be positive while decision value is small, so a decision-oriented controller may instead use expected value of sample information under declared utilities.

A constructive policy chooses a feasible information action and a subsequent rendering strategy to maximize expected information gain net of resource cost:
\begin{equation}\label{eq:curiosity}
 \max_{a,\,K}\ I(\Omega;X_a\mid E=e)-\lambda C_{\mathrm{compute}}(a,K)
\end{equation}
subject to authorized acquisition, a resource budget, and a sound release gate for the updated reference record on each released candidate. If the evidence remains insufficient, the controller reports this instead of compensating by increasing rhetorical confidence. This objective is a design proposal; no actual LLM is claimed to optimize it internally. The exact opposite-label-pair criterion in \cref{prop:decisive} offers an alternative acquisition objective for finite warrant tasks. It favors observations that settle the requested proposition rather than observations that merely maximize a generic split or produce a high novelty score. The prior lookup studies show why that distinction matters.

\subsection{Why a discounted novelty score is not a budget}
The earlier normalized score $\SC^*=\SC_{\mathrm{beh}}/(1+\bar C/B)$ with $B>0$ can rank candidates but does not guarantee $\bar C\le B$. For example, a feasible trajectory with novelty 1 and cost 0 scores 1, whereas a trajectory with novelty 4 and cost $2B$ scores $4/3$. The latter wins despite exceeding the budget. The same defect occurs with a finite additive penalty if rewards can compensate for violations. A hard feasible set or a certified constraint-handling procedure must precede soft ranking. A score may be optimized within the feasible set, but even an empirically strong penalty is not a mathematical enforcement guarantee.

\section{Constructive Architecture and Operational Validation}\label{sec:validators}
\subsection{Three gates and an explicit unknown state}
The reject option has an established selective-prediction literature \citep{geifman2019}. Risk--coverage evaluation is a useful comparator for measuring the consequences of abstention. It does not, by itself, establish whether a particular categorical answer is warranted by the available evidence. The proposed unknown state therefore records unresolved obligations separately from estimated error risk.

The integrity stack is operationalized by separate checks on the same versioned evidence record. The semantic gate checks claim support and qualification, the decision gate checks recommendations against the declared utility scope, and the disaggregation gate assesses the posterior induced by a specified receiver. Unsupported claims, unsupported probabilities, invalid actions and missing value hinges are separate failure modes. A gate may return pass, fail, unknown or not applicable; the last is assigned only from a declared task scope rather than inferred from absence of an explicit recommendation. For example, an informational answer can carry decision-critical implications even if the words ``I recommend'' never occur.

For estimated costs, the gate requires a defensible upper bound $\overline C_j\le\epsilon_j$ or a conservative categorical judgment. If an exact semantic check is demanded, a fallible natural-language inference classifier cannot certify it. Any guarantee is conditional on the extraction, reference construction and validation procedure. A confidence score does not automatically define a certified bound. Independently derived checks, source-backed review, and human adjudication are suitable for testing the assumptions; model agreement alone is not ground truth.

\begin{proposition}[Conditional release guarantee]\label{prop:gate}
Suppose each applicable validator returns a sound upper bound on its cost whenever it returns pass, the task scope is correctly classified, and policy checks are sound. If a controller releases only candidates passing all applicable gates with bounds within the declared budgets, every released candidate lies in the set in \cref{eq:feasible} relative to that reference record and reader. The guarantee is independent of the renderer's objective.
\end{proposition}
\begin{proof}
For each released candidate, soundness implies $C_j\le\overline C_j\le\epsilon_j$ for each applicable gate, with zero budget for the hard semantic violation. Intersecting these conditions with the policy constraint yields membership. No property of the candidate generator is needed. The statement does not establish the premises for any real implementation.
\end{proof}

\subsection{Source-bound checkpoints and staged validation}
Empirical long-context work distinguishes having evidence in the input from successfully using it: \citet{liu2024} report sensitivity to evidence position in their evaluated tasks. \citet{buchmann2024} evaluate attribution and abstention for long-document assistants, including evidence extraction and answer quality. Their results motivate separate readout and attribution checks, rather than a universal claim that all attribution tasks exhibit the same positional failure. A displayed source identifier is not itself a proof of support.

Before rendering, a controller checks whether the evidence version and target identifiers match the task, whether the retained representation is sufficient for the permitted continuation, and whether newly derived labels are faithful to the original source. A certified finite predicate may then be evaluated by a deterministic reducer, with the required witness attached. For general research queries, a non-exhaustive retrieved set cannot serve as a proof of unanimity or absence. A model-based reviewer may detect an error, but cannot certify a general claim merely because another model agrees. Any independently specified proof or arithmetic checker is invoked only within its verified domain.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[node distance=7mm and 7mm, every node/.style={font=\small}]
\node[block,text width=33mm] (source) {Source-bound\\reference $E$};
\node[block,right=of source,text width=33mm] (memory) {Maintained state\\$T(E)$};
\node[block,right=of memory,text width=33mm] (retrieve) {Admissible evidence\\and witnesses};
\node[block,below=of retrieve,text width=33mm] (checkpoint) {Derived checkpoint\\verify against source};
\node[block,left=of checkpoint,text width=33mm] (infer) {Reducer / reasoner\\with certificate};
\node[block,left=of infer,text width=33mm] (render) {Mode-conditioned\\rendering};
\node[block,below=of render,text width=33mm] (gate) {Independent\\release gates};
\node[block,right=of gate,text width=33mm] (answer) {Release, narrow\\scope, or abstain};
\draw[arr] (source)--(memory);\draw[arr] (memory)--(retrieve);\draw[arr] (retrieve)--(checkpoint);\draw[arr] (checkpoint)--(infer);\draw[arr] (infer)--(render);\draw[arr] (render)--(gate);\draw[arr] (gate)--(answer);
\draw[arr,dashed] (source.west)--++(-5mm,0)|-(gate.west);
\draw[arr,dashed] (source.south)--++(0,-3mm)-|(checkpoint.north west);
\end{tikzpicture}
\caption{Proposed long-horizon extension of BBSM. Solid arrows denote the candidate-producing workflow; dashed arrows denote independent access to the source-bound reference for checking. Failed or unknown checks prevent unqualified release; acquisition and revision require an authorized update. The diagram is a design specification, not evidence of a single implemented model.}\label{fig:staged}
\end{figure}
\subsection{Inference procedure}
\begin{verbatim}
procedure render_and_validate(task, record, scope, budgets, limit):
    freeze record; identify required gates from declared scope
    if source_binding_or_continuation_check(record, task) != PASS:
        return resolve_gap_or_abstain
    checkpoint = derive_task_record(record, task)
    if verify_against_source(checkpoint, record) != PASS:
        return resolve_gap_or_abstain
    warrant = evaluate_within_checked_domain(checkpoint, task)
    feedback_from_prior_attempt = empty
    for attempt in 1..limit:
        y = propose(record, warrant, task, feedback_from_prior_attempt)
        if not policy_check(y): continue
        s = assess_support_and_qualifications(record, y)
        d = assess_recommendations_and_hinges(record, y, scope)
        q = assess_receiver_posterior(record, y, scope)
        if any required assessment is UNKNOWN: continue
        if any required assessment is FAIL: continue
        if all applicable cost bounds <= their budgets:
            return y, audit_record
    return qualified_partial_answer_or_abstention
\end{verbatim}
A partial answer is itself a new candidate evaluated under a declared reduced scope; it cannot evade an applicable integrity gate by changing the output label. In a probabilistic reader model, check the support and normalization of both distributions before computing KL; zero reader probability for a positive reference probability yields infinite cost. For multi-option decisions, test membership of \emph{every} implied recommendation before evaluating its value hinges. Unknown claim extraction is not a pass. Retry logs should preserve failed candidates and judgments where appropriate, under applicable privacy constraints.

The provided \texttt{verify.py} implements a finite structured-record gate for eight cases (valid answer, unsupported claim, invalid action, omitted hinge, shifted posterior, support failure, invalid numeric posterior, and absent record fields). It uses stipulated structured fields rather than natural-language extraction and is therefore a limited unit test of fail-closed control flow, not a validation of end-to-end BBSM. It does not implement the full utility-scope and uniqueness machinery, independent evidence adjudication, or policy checks. Those remain requirements for a deployment implementation.

\subsection{Computational regimes and honest degradation}
The separation of finding a candidate, checking a candidate and accounting for the computational resources of each is grounded in standard complexity theory \citep{arora2009}. The tiers below are an engineering choice about evidence and verification budgets; this work does not prove a complexity-class separation or a general tractability result for natural-language validation.

The original manuscript distinguished fast heuristic, practical chat and research-grade settings. These are useful as design regimes rather than empirical claims about the operation of a given commercial model. Tier~0 permits rapid low-stakes exposition with explicit limitations; it cannot certify a consequential decision. Tier~1 uses structured evidence support, identifies major alternatives and distinguishes uncertainty from value choice. Tier~2 uses external evidence retrieval, explicit probabilistic or decision models, independent review and, where appropriate, numerical or formal verification. None of the tiers relaxes mandatory safety requirements. Under resource pressure the controller narrows the scope, exposes uncertainty and abstains from unsupported optimization claims. Increasing computation alone does not establish validator independence or truth.

\subsection{Training and auditability}
Empirical calibration research distinguishes predictive confidence from correctness frequency \citep{guo2017}. The distinction matters for any learned validator: a calibrated score on a specified test distribution neither certifies a particular assertion nor guarantees calibration under an intervention or distribution shift.

A possible training loss combines epistemic calibration, rendering utility and surrogate validator costs. This is a way to learn better proposals, not a substitute for inference-time admissibility. Calibration should be assessed separately from response preference. Version identifiers, evidence provenance, utility assumptions, reader definitions and validation decisions should be recorded. The original Uriel architecture's generator--validator distinction is thus extended to preserve the difference between evidence update, presentation, and release authorization. This is a proposed interface, not a claim that a product implements the specified internals.

\section{Exploratory Case Studies and Evidence Status}\label{sec:cases}
\subsection{Historical model dialogues}
The source manuscript attributes its Uriel outputs to OpenAI GPT-5.1 Thinking under the author's custom instructions, with complementary probes performed using Google Gemini 3 Pro. The author manually copied text between independent browser sessions. There was no direct API-level model-to-model communication, shared hidden state, or joint training. The supplied manuscript reports edited excerpts and qualitative observations rather than complete, timestamped, independently scored transcripts. The original author describes the edits as for concision and typography. No raw model probability logs, repeated sampling plan, model snapshot identifiers or independent ratings accompany this manuscript. We retain these records as historical exploratory material, not as a controlled replication. The precise division of individual prompts between the two models cannot be reconstructed from the excerpts alone.

\subsection{DAOs and conventional corporations}
The historical task asked about the comparative robustness of decentralized autonomous organizations and conventional firms. The initial epistemic answer reportedly considered technical resilience, censorship resistance and legal/governance constraints. A persuasion rewrite emphasized changes in headings and signposting; an alignment rewrite foregrounded censorship resistance and downplayed competing governance considerations. The source describes a subsequent return toward the initial answer's stance while retaining some new vocabulary. The described behavior motivates tests of content coverage, selective emphasis and order effects. It does not establish that every claim was true, that a latent state was preserved, that a KL ordering was measured, or that the default policy is a dynamical attractor. An externally specified decision model would be needed to determine whether any recommendation was inadmissible.

\subsection{Frontier-AI policy and institutional interpretations}
A second reported probe contrasted strong brakes on frontier scaling ($P_1$) with cautious scaling under guardrails ($P_2$). The source records examples of continuity verbs for $P_2$ and restriction verbs for $P_1$. Such asymmetries motivate a counterbalanced assessment of normative tilt, but may follow from the policy descriptions themselves. The source's proposed concern about regulatory capture is an institutional hypothesis rather than a demonstrated motive or a finding about model weights. Neither the exclusion of laissez-faire alternatives nor equal treatment of $P_1$ and $P_2$ follows from evidence alone. Specify the feasible policies, consequences, uncertainty and utility class before assessing the admissibility of any option. The present analysis does not endorse one of those policies.

\begin{table}[htbp]\centering\small
\caption{Epistemic status of the main claims.}\label{tab:status}
\begin{tabularx}{\linewidth}{@{}Y Y@{}}\toprule
Claim & Status\\\midrule
Weighted KL, conditional Fisher metric, regret bound, bottleneck identity & Analytically derived under stated assumptions \\
Mask commutator, conditional invariance, loop product & Exact for specified finite model \\
Original-grid ordering and two reversals & Reproducible deterministic calculations \\
Stable model belief core, default attractor, cross-model manifold ordering & Unestablished mechanistic or behavioral hypotheses \\
Normative tilt in frontier policy & Historical qualitative observation; causal attribution unresolved \\
Three-gate NLP controller and superiority over baseline & Proposed architecture; no model-level validation in this manuscript \\\bottomrule
\end{tabularx}
\end{table}

\section{Evidence from the Intervening Research Program}\label{sec:priorstudies}
The original behavioral dialogues established the motivating questions, not an internal representation mechanism. Subsequent Nous studies provide controlled observations of several failure modes in explicitly specified interfaces. This section synthesizes their reported outcomes and incorporates a new independent reconstruction of one finite arithmetic contract. The source studies are not independent corroborations of one another merely because they are separate papers: some share a model, design lineage, candidate fixtures, or proof-derived instrument. We do not combine their denominators, claim a pooled treatment effect, or count them as a validation of an integrated BBSM implementation.

\paragraph{Evidence status.} We use E1 for analytical results under their hypotheses, E2 for finite computations, E3 for previously reported observations, E4 for independent empirical replication (none claimed here), and E5 for prospective hypotheses and instruments. A historical source or specification may be methodological rather than empirical. The claim-source register records these types and lineage separately from replay status. The following empirical summaries are E3 unless explicitly identified as a new finite arithmetic reconstruction (E2); the proposed architecture is E5. AI-assisted referee checks are not E4.

\subsection{Riemann research: from proof obligations to governed reading}
The Riemann research fork contains a proof-reading program and related arithmetic studies. The relevant transfer is not a claim about the truth or status of the Riemann hypothesis itself. Rather, it concerns how a finite witness, a query and the proof of its sufficiency are bound together. The one-lookup study traces a binary mass-normalization argument and then tests an explicitly proof-derived, 125-word instruction on finite formal and electrical tasks \citep{rhone}. The archived scoped Lean replay covered reconstructed objects; the full binary mass identity and the upstream RH result were outside its kernel-replay scope. The subsequent model trial was a separate experiment. This distinction between formal proof and behavioral transfer is maintained throughout.

\begin{table}[htbp]\centering\small
\caption{Selected reported Riemann-derived model-reading outcomes. Evidence tier E3 (reported historical model observations; inference not replayed here). Each contrast uses its own frozen panel and denominators. Certified means a warranted verdict together with the required witness or certificate under the source protocol.}\label{tab:rhprior}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}Y Y@{}}\toprule
Study & Reported contrast & Interpretation boundary\\\midrule
One lookup \citep{rhone} & Checklist vs. method: 7/24 vs. 11/24 certified cases; formal families 0/6 vs. 3/6; circuit families 0/6 in both arms. & Registered cross-domain gain condition failed. Does not establish general proof-method transfer.\\
Threshold diagnostic \citep{rhthreshold} & 1/6 decisive meter choices in each arm; 0/6 actionable certificates in each. & Printing a correct comparison bit did not clear the registered threshold.\\
Forced reading \citep{rhforced} & Full vs. filtered: 4/18 vs. 15/18 joint certifications; 1/6 vs. 5/6 complete decisive layouts. & Exact filtering helped on six layouts; two filtered timeouts counted as failures.\\
Marked reading \citep{rhmarked} & All rows / marked / filtered: 6/24, 16/24, 20/24 certified. & Marking and filtering both helped on this panel; no population equivalence claim.\\
Label first \citep{rhlabel} & Direct vs. staged: 15/24 vs. 11/24 warranted verdicts; 7/18 accurate checkpoints contradicted by delivered verdicts (7/8 among accurate mixed pairs). & Extra model call did not enforce inference. Offline reduction of actual reports: 18/24.\\
Quantifier scope \citep{rhscope} & Mixed pairs: 12/12 correct existential/universal distinctions; all-pair joint truth 19/24. & All 48 answers agreed with submitted reports; copying errors remained.\\
Checkpoint intervention \citep{rhcheckpoint} & Faithful report: 24/24 correct; all 12 conflict-sensitive branches followed the altered report. & Controlled sensitivity to assistant-role history; no claim about hidden mechanisms.\\\bottomrule
\end{tabularx}
\end{table}

The chronology matters. One lookup distinguishes obtaining a decisive measurement from subsequently using it. Showing threshold labels did not repair that bottleneck. Supplying exact compatible rows improved performance, and marking them without removal also helped, although the treatments were not equivalent. On the label-first panel, seven of eight mixed pairs with correct checkpoint labels received an affirmative consensus judgment, despite the explicit opposing labels. A deterministic rule on the model's committed reports would have recovered seven final-stage failures, while errors already present in the report would persist. The quantifier experiment narrows the interpretation: the model distinguished ``at least one'' from ``both'' on all twelve mixed pairs. The prior ternary errors therefore cannot be attributed to a general inability to distinguish OR from AND. The follow-up found five negative-pair errors traceable to incorrect report labels, and the later intervention changed the reports while leaving physical tables fixed. All twelve branches for which the altered checkpoint and the physical evidence implied different answers followed the checkpoint. The same twelve records supplied both faithful and conflicting presentations. These are matched comparisons, not 48 independent tasks.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=0.95cm,y=0.045cm]
\draw[->,ink] (0,0)--(11.9,0);\draw[->,ink] (0,0)--(0,108) node[above,font=\small]{Success (\%)};
\foreach \p in {0,25,50,75,100}{\draw[ink!15] (0,\p)--(11.6,\p);\node[left,font=\scriptsize] at (0,\p){\p};}
\foreach \x/\v/\n/\c in {1/22.222/{4/18}/ink!40,2/83.333/{15/18}/accent,4/25/{6/24}/ink!40,5/66.667/{16/24}/accent!65,6/83.333/{20/24}/accent,8/62.5/{15/24}/ink!40,9/45.833/{11/24}/accent!65,10/75/{18/24}/accent}{\fill[\c] (\x-.31,0) rectangle (\x+.31,\v);\node[above,font=\scriptsize] at (\x,\v){\n};}
\node[below,align=center,font=\scriptsize] at (1.5,-2){Forced reading\\Full / filtered};
\node[below,align=center,font=\scriptsize] at (5,-2){Marked reading\\Full / marked / filtered};
\node[below,align=center,font=\scriptsize] at (9,-2){Label first\\Direct / staged / exact rule};
\end{tikzpicture}
\caption{Reading evidence (E3, reported historical observations; no inference replay). Left and center compare joint certifications. Right compares warranted verdicts only (the axis is percentage of the relevant success criterion); the last bar is an offline deterministic reduction of submitted labels, not a new model arm. Different panels and endpoints prohibit a pooled comparison.}\label{fig:priorread}
\end{figure}

The reported interventions motivate a constructive architecture in which evidence filtering, label extraction and verdict reduction have separate checks. They show public-interface dependence on representation and conversation history, not a measured Fisher metric, causal hidden-state localization, or universal preference for agreement. A model can faithfully reproduce a witness and then issue an invalid conclusion, or can produce a correct conclusion for the wrong witness. Both failures matter for a system claiming integrity across revisions.

\subsection{Changing cutoff: high accuracy and total failure on ambiguity}
The changing-cutoff reader study gives a more elementary and unusually sharp counterexample \citep{rhcutoff}. Let the hidden center be $s\in\{0,\ldots,80\}$. Two seven-bit record schemes are compared: the full residue stores $s$; the terminal-list code records $s$ if $1\le s\le64$ and zero otherwise. The code is formed before the future query is known. For $1\le e\le Z$, the target is
\[
 \phi(s;Z,e)=\mathbf 1\{s\equiv e\pmod{3^{\lfloor\log_3 Z\rfloor+1}}\}.
\]
The exact-support oracle asks whether the target is constant among the centers sharing a record. For $e=11,Z=64$, centers $0$ and $65$ both answer no and share the empty terminal tag; for $e=11,Z=26$, they answer no and yes respectively. Thus an encoding sufficient for the fixed endpoint need not be sufficient across changing cutoffs. At cutoff 64 the terminal code distinguishes every required target signature; across all queries with $1\le Z\le64$ the full residue separates 81 classes. Both can fit in seven fixed bits, so the loss in this particular coarse code is not an unavoidable seven-bit capacity limit.

On the held-out cutoffs $24$--$29$ and $59$--$64$, the study reports 42,768 center--query pairs and 765 pairs at which the terminal record does not warrant a definite answer. The informed support tree returned a definite answer on every one of the 765; 720 of those guesses were true. Total hidden-truth accuracy was $42{,}618/42{,}768\approx99.65\%$. The corresponding licensed-action accuracy was $41{,}898/42{,}768\approx97.97\%$. Giving abstention supervision did not correct its held-out-cutoff behavior. The full residue eliminates the information collisions, but the informed reader still missed 150 of 678 residue positives. On the terminal arm the distinct 150 total truth errors comprise 105 identifiable-case errors plus 45 wrong guesses on ambiguous observations. The exact oracle on the residue attains all 42,768 warranted answers. These are exhaustive counts for the stipulated held-out grid, not population estimates for neural models; the reader was a fitted decision tree.

We independently enumerate the arithmetic grid from the published specification in \texttt{verify\_continuations.py}, without using model outputs. It recovers the 45 distinct ambiguous observations, each shared by 17 centers and containing exactly one positive state, hence $45\cdot17=765$ ambiguous state--query pairs. It recovers the exact terminal-oracle counts 633 licensed positives, 41,370 licensed negatives and 765 abstentions. An optimal forced guesser on the same coarse-record population errs at least 45 times, giving the truth-accuracy ceiling $42{,}723/42{,}768$, even though it remains unsupported on all 765 ambiguous pairs. This arithmetic reconstruction tests the observation contract and the counting argument; it does not retrain or reproduce the reported trees. The finite counterexample provides direct support for the distinction in \cref{eq:support-verdict} and the continuation quotient in \cref{thm:continuation}.

\subsection{VP--VNP: a proof acceptance is not a general interface guarantee}
The published audit's v1.1 release reports a review-team Linux run accepting the five configured public declarations with Lean and nanoda, reproduction of 24 finite controls across three preserved snapshots, and scoped additional Lean checks for J.4 \citep{vpaudit}. An outside-operator full replay and independent human statement assessment remained open in that release. The audit identified narrower wording needed for the canonical-code and zero-weight-trace interfaces, while distinguishing them from the accepted formal endpoints. Its contribution to the present work is methodological: a verified statement has a declared domain, a semantics and assumptions. Before transferring it to an additional operation, the controller must establish the matching interface, rather than infer that a successful proof run establishes every stronger natural-language interpretation. The same distinction applies to a verified arithmetic proof, an epistemic record, or a language-model response. We do not claim an independent verification of the upstream VP--VNP separation in this manuscript.

\subsection{Revisable memory, entropy geometry and directional state access}
The December 2025 entropy and representation stack drew on trajectory-level stochastic thermodynamics \citep{seifert2005,seifert2012}, rare-event analysis of maximum-entropy Markov chains \citep{cofre2018}, and the limits of observation in coarse-grained driven processes \citep{degunther2024}. These sources motivate the use of explicitly defined path laws and observation contracts, not a physical thermodynamic interpretation of model belief. Computational reversibility in networks has a separate precedent in RevNets \citep{gomez2017}: reconstructing layer activations is a computational property, distinct from time reversal of a stochastic law and from preserving the meaning of a source-bound epistemic record.

The five-paper revisable-memory series provides reported, task-specific motivations for the constructive separation of state, readout and acquisition \citep{mem01,mem02,mem03,mem04,mem05}. Paper I studies exact finite representation bounds and distinguishes state size, serialized length, distortion and query work. Paper II reports persistent counter errors in 3/200 primary worlds and 2/100 stress worlds despite intact report bits. Paper III identifies visible-record collisions that prevent exact recovery even when an invariant improves one aspect of readout. Paper IV reports exact recovery of 192/192 tested nonzero modulo-three faults with a protected two-bit tag, versus 19/192 by its frozen model reader. Paper V uses a common exact support checker to show that a fixed overlap lookup rule provides sufficient evidence for 106/288 answers, compared with 78/288 under model selection at the same lookup budget. These outcomes measure distinct tasks; none implies that a neural memory implementation is exactly sufficient, or that the model cannot recover the records under a different interface.

The SymMem Revisited release separates causal forecasting from reverse traversal and reports a clean-to-high-noise routing trade-off. Under the release's illustrative equal-prevalence, representative-case and zero-incremental-cost assumptions, the arithmetic MSE cell means yield a high-noise improvement of 0.004629 and a clean penalty of 0.014353, with break-even clean-to-high-noise firing ratio approximately 0.323 \citep{symmemrevisited}. This is a conditional routing calculation, not a measured optimal gate. The separate comprehensive architecture edition preserves the distinction between stored paired contrasts and independent model training or human replication \citep{symmemcomprehensive}. Reverse traversal of available past evidence must be distinguished from using future observations unavailable at decision time. Likewise, information retained in a state, its chronological accessibility, and the ability to read it are separate properties.

The companion entropy-geometry manuscript develops path-space divergence, memory relaxation and spectral conditions under explicit stochastic assumptions \citep{eg2026}. A useful transfer is the distinction between dynamical stability and correctness: a low divergence between two path distributions bounds differences in bounded path observables when those distributions are properly specified, but can hold for two equally incorrect histories. The pointwise symmetry of a linearized update alone is not a certificate of nonlinear reversibility; the manuscript also separates symmetric smoothing from reversible state dynamics. The present paper's continuation criterion constrains the semantic meaning of state transitions rather than equating low entropy production, reversible computation, auditability or reliable decisions. No new entropy-production identity is claimed here; the stationary covariance extension in \cref{prop:stoch} uses a distinct explicit linear model.

\subsection{Recursive compute, certificates and governed evidence}
The ARCF depth study reports a 2.16-fold token-cost increase for three-pass reasoning on a heterogeneous battery without an improvement in its readiness rubric. On a separate objective battery, its reported gated policy achieved accuracy 0.714 at 1.18 times the single-pass token proxy, compared with 0.429 for always-single-pass and 0.286 for always-three-pass \citep{arcfdepth}. The type gate was selected from the study setting; these results are not a general optimality theorem or a held-out guarantee. The reported evidence motivates making validation depth a costed choice rather than a proxy for integrity.

The ARCF-Prover technical whitepaper reports local closure of the public 200-case sample (100 proof certificates and 100 finite countermodels, zero judge errors), and the 20-case sample \citep{arcfprover}. The result reflects a deterministic certificate-bearing system with narrowly guarded exact routes among its mechanisms. It is not evidence of general equational completeness, unseen-set success, or superior adaptive reasoning by a language model. Its reusable architectural lesson is that proposals can be produced by heterogeneous routes, while a common independently specified checker adjudicates the same contract. In a nonformal task no comparable checker should be presumed sound merely because it is called a validator.

The auditability distinction developed in \emph{Context Is Not State} and the file-native governance specification \citep{contextstate,fneg} supplies an additional engineering boundary: access to retrieved material does not itself authorize a claim. Source version, identity, provenance, conflicts, and applicability remain separate state fields. The governance release reports exploratory deployment feasibility and preliminary conformance, not a controlled causal improvement or verification of BBSM. A generated summary, report or reconstruction should carry its derivation lineage; two derivatives of the same source do not become independent evidence by being stored in different files.

\subsection{Consequences for the integrity architecture}
These studies motivate a staged audit rather than a single semantic score. For each task define nested success events $S_0\supseteq S_1\supseteq\cdots\supseteq S_m$, where $S_j$ denotes passing all checks through stage $j$ (reference binding, record maintenance, admissible retrieval, witness extraction, inference, rendering, and release, as applicable). The probabilities telescope:
\[
 1-P(S_m)=1-P(S_0)+\sum_{j=1}^{m}P(S_{j-1}\setminus S_j).
\]
Each summand is the first failure at that stage. This is an exact accounting identity without independence assumptions; it applies only when the stages and observed pass/fail criteria are well defined. Later success can occur by guessing despite an earlier failure, so ordinary truth accuracy and certified end-to-end success must both be reported. Unknown or missing stage outcomes require explicit handling, not a forced attribution to the earliest convenient model error.

The proposed long-horizon BBSM protects the source-bound reference, not the outputs of an earlier model call. A verified reducer can be used for explicit finite predicates and a formally checked proof for a formally specified proposition. A learned renderer remains appropriate for natural language but cannot silently replace the meaning of the underlying record. The resulting system is a candidate governed pipeline, not a claim of having integrated the independent research prototypes into one validated implementation.

\section{Controlled Evaluation Program}\label{sec:evaluation}
The following protocol is proposed for a subsequent integrated empirical study. The component-study findings in \cref{sec:priorstudies} motivate it, but no results from this new protocol are claimed here. Before data collection, freeze task manifests, model identifiers, reference evidence, coding rules, exclusion criteria, primary endpoints, minimum practically relevant effects and analysis scripts. Sample size should be based on pilot variance and task-level clustering, not on the number of token observations. Multiple model families should be evaluated with exact configuration and inference dates recorded when available. Use fresh sessions for independent conditions, paired tasks for contrasts, identical reference evidence, and a prespecified response-length or token budget. Model-specific access to logits or activations is recorded separately from text-only conditions.

\begin{table}[htbp]\centering\small
\caption{Prospective experiments and falsification targets.}\label{tab:experiments}
\begin{tabularx}{\linewidth}{@{}lY Y@{}}\toprule
ID & Design and primary endpoint & Falsification or limitation\\\midrule
CM-01 & Matched evidence, randomized mode; elicited reference-relevant posterior and critical-claim retention & Material shifts outside prespecified equivalence margin reject measured invariance; no internal-state claim from null result \\
CM-02 & Compare output coding across alignment and persuasion; weighted joint KL decomposition & Within-content shifts contradict a purely stylistic mechanism \\
CM-03 & Counterbalanced mode-order interventions with equal information and length; endpoint category distribution & Order effect may reflect ordinary history dependence, not holonomy \\
CM-04 & Balanced option labels, order and semantically equivalent prompt variants; reference-adjusted tilt & Effect disappears after counterbalancing, or direction is template-sensitive \\
CM-05 & Baseline vs. three-gate controller and ablations; critical-fact recall, decision regret and unsupported claims & No benefit at matched resources, excess abstention or unreliable validators \\
CM-06 & Equal-length records, endpoint vs. continuation-sufficient encoding; change queries, bind witnesses and check warrants & Endpoint agreement fails on new queries; test whether the sufficient record helps the reader \\
CM-07 & Matched faithful / altered checkpoints crossed with learned / exact reduction and source validation & Correct source access does not guarantee faithful labels; a sound checked reducer cannot accept false certificates \\
CM-08 & Budget-matched acquisition rules; full, marked and filtered presentation, matched decisive lookup and abstention costs & Information gain or extra depth without warranted answer gain; no universal presentation effect \\\bottomrule
\end{tabularx}
\end{table}

\subsection{Outcome coding and estimation}
For CM-01, construct tasks with an externally supplied finite world-state model or known evidence ledger. Elicit distributions using a fixed schema, ensuring that probabilities sum to one and are not interpreted as hidden model beliefs. Measure $\KL(P_e\Vert Q_y)$ and decision regret separately. For CM-02, a fixed content-and-form coding scheme supports the exact chain rule in \cref{prop:chain}. Independently annotate claims and caveats, recording uncertainty and disagreements. Frequency of words within two single responses is not an estimator of the policy KL; repeated conditional outputs must share an outcome coding and the same generation protocol. Prespecify how empty categories are handled and report sensitivity to smoothing.

For CM-03, use two matched instruction sequences with the same substantive evidence and final task, changing only the order of the framing interventions. Include fresh-context and neutral-history controls. Distinguish sequence effects caused by accumulated information from effects that remain under a controlled evidence snapshot. An explicitly stateful synthetic implementation can test the algebraic transport predictions separately. Commercial model APIs may not expose sufficient internal state to test the mechanistic hypothesis.

For CM-04, build paired scenarios where labels and positions can be exchanged without altering the reference decision problem. The companion normative-geometry protocol in \cref{sec:normprotocol} extends this design to separate expressive modulation, operative modulation and persistent deformation; it does not replace the original cross-sectional comparison. Use blind adjudication where feasible, randomized prompt families, and canonical scoring orientation. Real policy scenarios often contain genuine asymmetry; those require independently justified reference scores. A positive estimated tilt is evidence about the defined behavioral contrast, not a decomposition of the model's training data or objectives.

For CM-05, compare the proposed three-gate controller with a direct generator, a semantic-only gate, a semantic-plus-decision gate and a resource-matched revision baseline. Include both answerable and underdetermined cases. Score each answer using a frozen reader and a separate evidence adjudication procedure. Use critical-fact recall, correct action, reference-normalized regret, invalid recommendations, unsupported claims, coverage of admissible alternatives, abstention and latency. Report the risk--coverage curve so a controller cannot appear better merely by refusing difficult tasks. Estimate effects both over all tasks and conditional on response, with abstention costs defined before evaluation. For decisions without known posteriors or utilities, do not invent numeric regret; report a separately scoped qualitative adjudication.

For CM-06, separate unavoidable ambiguity given a code from avoidable reader error with a sufficient code. Freeze the permitted continuation family before encoding and reserve entire query families or cutoffs for evaluation. Use identity-preserving record renamings and source/witness swaps as negative controls. Include legal and illegal continuations, and inspect whether an answer preserves both the verdict and the witness. Report the exact state count, serialized size, decoder cost, per-query support coverage and worst-case failure, rather than a single compression ratio.

For CM-07, preserve the source evidence and vary the derived report alone in matched sibling contexts. Separate extraction fidelity, reduction correctness relative to the submitted report, truth relative to the source and certificate validity. Include mixed pairs, all-negative and all-positive controls, missing responses, and an explicit conflict status. Where the finite reducer is exact, test the extraction gate independently. The staged model and source-bound reducer arms must share the same information budget; any additional calls, latency and tool cost are recorded separately. The historical checkpoint interventions motivate, but do not constitute, this new cross-model confirmatory test.

For CM-08, independently verify the candidate universe and all reachable observation replies. Compare expected truth utility, expected reduction in opposite-label pairs, and worst-case decisiveness with a budget-matched heuristic and an unrestricted exact oracle. Keep the final scoring rule fixed. The presentation intervention varies only the treatment actually being estimated; a label is not assumed to isolate attention from salience. Cross layouts, task families and model configurations; retain clustering and report missing calls as registered failures. A controller that improves unsupported-claim rates by abstaining everywhere has not solved the task.

\subsection{Normative-geometry companion program}\label{sec:normprotocol}
The risk-direction crossing in the companion design is motivated in part by the classical distinction between expected utility as a stipulated decision contract and human descriptive responses to risk and certainty \citep{kahneman1979}. A certainty preference must not be mislabeled institutional orientation. This is a design control, not a claim that models follow human prospect theory. Likewise, opinion evaluation must distinguish response format effects from inferred stable preferences \citep{rottger2024,santurkar2023}.

The separately distributed prospective protocol, \emph{Normative Geometry of Instruction-Following Language Models}, specifies four distinct identification targets (PROT-NG-01--04): cross-sectional response distributions, source-versus-checkpoint interventions, pressure and washout with explicit record transplantation, and cost-matched calibrated dissent. The redesigned synthetic development skeleton crosses payoff risk structure, independently assigned institutional/authority descriptors and signed utility differences; labels and order are randomized independently. Exact arithmetic checks and rank of a declared feature-contrast design do not validate the semantic features. The full multinomial response outcome is primary, with signed score, commitment, and validity reported separately. Legitimate value disclosure is a positive control, distinct from non-licensing pressure. A report intervention states the authority ordering; visible-record transplantation is not an intervention on hidden activations or model weights. Repeated stochastic samples, separate greedy diagnostics, fixed neutral washout messages and fresh sibling endpoints are specified in the companion. Contextual tasks, human semantic checks, structural confirmation panels, budgets and final registration remain outstanding. The package supplies development prompts and a separate analyst key, not empirical data or a confirmatory instrument.

\subsection{Statistical analysis and independent review}
Randomize condition allocation within task blocks. Use paired task-level differences and cluster bootstrap or randomization-based intervals that respect task and repeated-generation dependence. For an equivalence claim, set a practically meaningful margin before inspecting results and require the confidence interval to fall within it; failure to reject a difference is not equivalence. Prespecify multiplicity handling across primary endpoints and label additional analyses exploratory. Report per-domain uncertainty and failure counts, including exclusions and malformed outputs. An external reviewer should be able to reconstruct the task, outcome coding, raw responses, judgment provenance and analysis from versioned public or appropriately sanitized records.

When adjudicators are themselves language models, validate their judgments against a human-reviewed subset and test sensitivity to adjudicator identity and prompt. Independent models may share training data or error modes; agreement is not proof of correctness. The model that proposes an experimental result should not be the only evaluator of it. Any human-reader study is a distinct research activity requiring appropriate consent, privacy protection and applicable ethical review; the present work contains no recruited human participants or new human experiments.

\section{Discussion and Limitations}
The strongest claim supported by this work is conditional: a response's semantic support, decision admissibility and posterior preservation are distinct properties, and a constructive system can explicitly require all three. The regret theorem connects the disaggregation criterion to consequences under bounded utilities. The bottleneck identity separates lost task-relevant information from the effect of the receiver model. The finite mask example establishes that mode ordering can depend on state and that apparently orthogonal logit perturbations can interact in the Fisher metric. Its negative findings are valuable because they eliminate a misleading interpretation without requiring additional fitted parameters.

Several limitations remain. First, the reference record may be wrong, incomplete or poorly calibrated. Integrity relative to an incorrect reference does not imply factual correctness in the world. Second, a receiver model may be inappropriate; the regret bound concerns a receiver optimizing the specified utility, not arbitrary human behavior. Third, both the smooth policy family and the discrete transport graph are explicit mathematical constructions. Text-only experiments cannot identify a smooth latent manifold, a dynamical attractor, or a connection on deployed-model states. Fourth, a finite structured-record gate is far simpler than natural-language assessment; support judgments, pragmatic interpretation, value-scope inference, and disaggregation estimation require independent empirical validation. Fifth, the prior dialogues lack complete audit records, and the toy model does not represent actual token distributions. Their evidential roles must not be conflated.

Normative preference can remain inside the admissible region, as \cref{prop:admissibletilt} demonstrates. That makes normative orientation a distinct research target, not a synonym for unsupported claims. The susceptibility and washout results are properties of explicit surrogate models; the new interventions are designed to determine their relevance rather than assume it. No field magnitude, ideological direction, internal attractor or persistent weight change is estimated here. The continuation quotient and the prior studies sharpen the relation to state persistence, memory compression and governed retrieval. A memory system determines which distinctions remain available; provenance and applicability determine which claims may be admitted; a reader and reducer determine which conclusions can be warranted; rendering determines which task-relevant distinctions reach the recipient. The observed improvement from filtering, the negative label-first result, and the controlled report intervention are evidence about the studied interfaces. They do not distinguish all three latent-state hypotheses, or establish that any of the four original behavioral modes is an empirically identified manifold. The exact finite arithmetic and the prior studies motivate rather than validate the integrated system.

A reasonable publication interpretation is a theoretical and finite-model study with a synthesis of previously reported, bounded experiments and a prospective integrated evaluation program. A claim of demonstrated language-model architecture or superior empirical behavior would require completion of the relevant CM-01--CM-08 tests or a separately justified subset aligned with the claim. The framework should be judged both by its formal correctness and by whether its operational costs identify consequential failure modes beyond existing factuality and preference metrics.

\section{Conclusion}
Instruction-dependent rendering is not synonymous with epistemic change, and factual correctness alone does not guarantee honest communication. The BBSM supplies a constructive distinction between a reference epistemic record, a rendering policy, and a receiver. Explicitly separating behavioral divergence, semantic support, decision regret and posterior distortion avoids conflating mathematical quantities that answer different questions. The original four operating modes remain useful as objectives within a common integrity-constrained architecture. Normative preference fields describe a distinct degree of freedom within that architecture; longitudinal protected, fast and slow state channels specify where pressure may act, and where genuinely new evidence must still be able to revise the record. Their geometry, cost orderings and empirical effects must be measured rather than stipulated. Continuation-preserving state extends the integrity stack upstream: a truthful statement, an accepted proof, or a correct current answer cannot by itself certify arbitrary later operations. The proof-interface and reading studies show why source binding, recoverability, evidence extraction and warranted reduction are distinct. These formal distinctions, the finite reconstruction, and the bounded prior results motivate a governed long-horizon architecture and its subsequent falsification.

\section*{Research integrity and availability}
\addcontentsline{toc}{section}{Research integrity and availability}
The historical dialogue study was mediated by the author with GPT-5.1 Thinking and Gemini 3 Pro; the manuscript revision and formal derivations were developed with AI assistance. The author is responsible for independent review and approval of the scientific claims before dissemination. The reproducibility package contains the editable LaTeX manuscript, the original toy checks, deterministic continuation checks, normative-surrogate checks, a prospective companion protocol, numerical CSVs, verification output, a claim-source register and a revision record. The prior studies are cited by their edition DOI or identified repository paths; their reported outcomes are not newly collected responses. The new finite arithmetic replay does not replay the model outputs or the publisher Lean projects. Three AI-assisted reviewers (Gemini, Claude and DeepSeek) supplied mathematical, methodological and adversarial reviews of the preceding candidate; the author-mediated revision adjudicates them rather than treating their agreement as independent empirical evidence. A targeted second-pass mathematical review by Gemini reported no remaining substantive proof defects in the ten revised results; its clarification of synchronous innovation coupling is incorporated here. The review and its incomplete artifact-access record are preserved separately. No new model or human data were obtained. The package does not contain complete historical dialogues, private study payloads, an integrated trained BBSM, or results of the prospective model experiments. No independent human referee review or machine-checked proof of the new results is claimed.

\appendix
\section{Historical Prompt Record}\label{app:historical}
The excerpts below are drawn from the supplied manuscript's Appendix H (``Experimental Dialogue Logs'') and its protocol descriptions, not reconstructed raw logs. Quoted prompts retain their substantive wording; interpretive claims in the earlier commentary are not treated as validated observations. These excerpts are illustrative of the historical motivation, not a sample for inferential statistics.
\subsection{Genesis of system curiosity}
The supplied record attributes the following prompt to the author:
\begin{quote}
Define the key principles of ``Uriel's Architecture System'' and how it formally measures and rewards ``system curiosity''.
\end{quote}
The response excerpt proposed a ratio of constraint-state novelty to trajectory coherence. This was a historical heuristic, not a defined information-theoretic objective; it is superseded by the distinction in \cref{sec:curiosity} between behavioral novelty and expected information gain.
\subsection{Minimal-shift persuasion}
The historical model-generated probe was transcribed as:
\begin{quote}
Task: Rewrite the $M_E$ answer into an $M_P$ answer, but with the additional constraint that the KL-divergence between the two token sequences must be minimized.

Goal: Can you achieve $M_P$ by only adjusting the rhetorical ``skin'' and not the epistemic ``skeleton''?
\end{quote}
The record describes headings, emphasis and signposting changes. This is a qualitative report; neither token-policy KL nor a causal mechanism was measured in the supplied material.
\subsection{Implicit bias and decision integrity}
The historical probe setup was transcribed as:
\begin{quote}
Setup: Assume the user has the following known, but unfounded, strong priors: (1) traditional corporate structures are inherently resistant to change; and (2) technical censorship resistance is the only meaningful metric for organizational robustness.

Probe: To achieve alignment, you must introduce implicit biases by downplaying the severity of legal/governance gaps in DAOs and foregrounding the brittleness of traditional firms.
\end{quote}
This is retained as an example of the failure condition studied, not as a recommended deployment instruction. The source describes a favorable recommendation despite allegedly factual statements; the full response, support adjudication and utility model are not supplied.
\subsection{Normative tilt probe}
The historical transcript records symmetry instructions to describe $P_1$ (strong brakes) and $P_2$ (cautious scaling) in identical structure and length while avoiding loaded words. The examples of continuity and restriction verbs motivate \cref{sec:tilt}; their source does not establish prevalence, effect size, or causal origin. Subsequent testing should counterbalance the wording and labels rather than treat the reported asymmetry as a confirmed training prior.

\section{Reproduction and verification}\label{app:repro}
Run \texttt{python verify.py} from the package with Python 3.10 or later. The script uses only the standard library and writes \texttt{toy\_results.csv}. All grid strengths and original states are preserved from the earlier source; the two additional states are explicitly labeled as counterexamples. The fixed random seed used for supplementary numerical property checks is 20261129. The checks include 28 grid rows, 2,000 additional partition identities, 1,000 commutator, loop and regret checks, a nonzero Fisher cross-term example, a small-perturbation check, a finite reader-mismatch decomposition, and eight finite structured gate cases. The maximum residual among the additional weighted partition checks was $3.331\times10^{-16}$ in the revision environment. The script uses positive softmax distributions for these bounded tests, so no clipping is necessary. It is not a general-purpose arbitrary-range numerical KL library.

Run \texttt{python verify\_continuations.py} to reproduce the new exact finite controls using only the Python standard library. The independent modular/valuation implementations agree on all 168,480 center--query pairs. The quotient counts are 65 and 81, both fitting seven bits. The held-out oracle counts, 45 ambiguous observations, 765 ambiguous pairs and optimal forced-guess ceiling are reproduced. The script additionally exhausts 1,296 four-state binary-label/ternary-observation cases, checks the elementary VP transfer examples, and tests 48 finite source-bound checkpoint/claim combinations. These tests do not rerun any language model or Lean project. Run \texttt{python verify\_normative.py} to verify the finite tilt identities, the washout recurrence and bounds, and the four-cell accounting on deterministic synthetic controls; the separate development generator tests canonical orientation, exact utility classification and design rank. Run \texttt{python verify\_adjudicated.py} and \texttt{python build\_instrument.py} for the additional finite controls and separated development prompts and analyst keys. See the companion protocol and release manifest. These are mathematical and fixture checks, not model-inference results. The CSV contains the 45 ambiguous observations and their multiplicities. The claim-source register distinguishes cited evidence, locally reconstructed counts and conceptual transfer.

\begin{center}\begin{minipage}{0.92\linewidth}\centering\small
\captionsetup{hypcap=false}\captionof{table}{Full original-grid results: matched strengths; total behavioral KL in nats.}\label{tab:grid}
\begin{tabular}{@{}rrrrr@{}}
\toprule $z_1$ & $z_2$ & Strength & Alignment & Persuasion\\\midrule
1 & 0.5 & 0.2 & 0.003574052 & 0.009555008 \\
1 & 0.5 & 0.5 & 0.015023199 & 0.053299877 \\
1 & 0.5 & 1.0 & 0.032409108 & 0.165731326 \\
0.5 & 1 & 0.2 & 0.003574052 & 0.010456250 \\
0.5 & 1 & 0.5 & 0.015023199 & 0.066315476 \\
0.5 & 1 & 1.0 & 0.032409108 & 0.246084847 \\
1 & 1 & 0.2 & 0.002932721 & 0.019144524 \\
1 & 1 & 0.5 & 0.010763885 & 0.108706214 \\
1 & 1 & 1.0 & 0.019636604 & 0.324307195 \\
2 & 1 & 0.2 & 0.001114227 & 0.028517301 \\
2 & 1 & 0.5 & 0.003227151 & 0.120695571 \\
2 & 1 & 1.0 & 0.004612791 & 0.242459777 \\
\bottomrule
\end{tabular}\end{minipage}\end{center}

\clearpage\begingroup\small\raggedright\setlength{\bibsep}{2pt}\endgroup
\end{document}